\documentclass[12pt]{article}
\usepackage{amsmath, amssymb, amsthm, mathrsfs}
\usepackage{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{cleveref}
\allowdisplaybreaks
\hypersetup{
	colorlinks=true,
	linkcolor=blue,
	citecolor=blue,
	urlcolor=blue
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{corollary}{Corollary}[section]
\newtheorem{remark}{Remark}[section]

\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{remark}{Remark}{Remarks}

\crefname{section}{\S}{\S\S}\Crefname{section}{\S}{\S\S}
\crefname{subsection}{\S}{\S\S}\Crefname{subsection}{\S}{\S\S}

\title{Closed-Form Adiabatic Asymptotics of the Solution of the Amsler Equation}
\author{Anton Yu. Kalmykov\thanks{Corresponding author, e-mail: anton@kalmykov.net}\\[0.5ex]
	\small Independent researcher, Russia, Moscow\\
	\small ORCID: 0009-0001-7185-4367}
\date{}

\begin{document}
	\maketitle
	
	\begin{abstract}
		We consider the regular solution \(y(x;s)\) of the Amsler equation \((xy')'=\sin y\),
		\(y(0)=\pi s\), \(y'(0)=\sin\pi s\), with \(s\in(0,1)\), and prove that as \(x\to\infty\)
		it is approximated, with accuracy \(O(\tau^{-5/2})\) for \(\tau=2\sqrt{x}\), by an explicit
		closed-form adiabatic ansatz \(y_{\rm ad}\): a libration of the pendulum \(w''+\sin w=0\) (\(w=y-\pi\))
		whose parameter \(m_0(\tau)\) is determined by the adiabatic invariant
		\(\tau\,\ell(m_0)=\pi\nu\), where \(\ell(m)=E(m)-(1-m)K(m)\) and
		\(\nu=\pi^{-1}\ln\csc\frac{\pi s}{2}\), and whose phase is
		\(\Phi=\tau f(m_0)+\Theta_0-\frac{1}{8\tau}\) with
		\(f(m)=E(1-m)-mK(1-m)\) and \(\Theta_0=C_2+\nu(1+\ln\frac{8}{\nu})\); explicitly,
		\(y_{\rm ad}(x)=\pi+2\arcsin\!\bigl(\sqrt{m_0}\,\mathrm{sn}\bigl(\tfrac{2K(m_0)}{\pi}\Phi\,\big|\,m_0\bigr)\bigr)\).
		The proof combines elementary adiabatic analysis of the damped pendulum
		(residual estimates, absence of low-order resonances, an approximate fundamental system)
		with two external inputs stated explicitly: Maevsky's asymptotics for \(y\) and the
		Its--Novokshenov/Kitaev connection formula for the sine-Gordon (\(D_8\)) reduction of the Painlev\'e III equation.
		The matching of the two determines the amplitude and phase constants in closed form,
		\(C_1=\sqrt{8\nu}\), \(C_2=\frac{5\pi}{4}+\arg\Gamma(1+i\nu)-3\nu\ln2\); in particular,
		the result is a closed-form description of the large-\(x\) behaviour of every
		regular solution (up to the symmetries \(y\mapsto-y\), \(y\mapsto y+2\pi\)), conditional on the two external inputs and with no fitting parameters.
	\end{abstract}
	
	\medskip
	\noindent\textbf{Keywords:} Painlev\'e equations, Amsler equation, sine-Gordon equation,
	adiabatic invariants, connection formulas, elliptic integrals.
	
	\medskip
	\noindent\textbf{MSC 2020:} 34E20, 34M55, 34M50, 33E05, 35Q51.
	
	\newpage
	\tableofcontents
	\newpage
	
	\section{Main result}\label{sec:main}
	
	\textbf{Notation and conventions.} Throughout, \(s\in(0,1)\) is the parameter of the initial condition, \(x\ge0\) is the independent variable of the Amsler equation~\cite{Amsler1955,PopovMaevskii2007}, \(\tau=2\sqrt{x}\), and \(y=y(x;s)\) denotes the solution of
	\[
	(xy')'=\sin y,\qquad y(0)=\pi s,\quad y'(0)=\sin\pi s,
	\]
	which is the regular solution at the singular point \(x=0\) (it exists, is unique and smooth on \([0,\infty)\), see \cref{lem:exist}); we also use \(w=y-\pi\). The number \(\nu=\nu(s)=\frac1\pi\ln\csc\frac{\pi s}{2}=-\frac1\pi\ln\sin\frac{\pi s}{2}>0\) is the monodromy exponent (\cref{sec:amsler-mono}).
	
	\emph{Elliptic integrals.} For a parameter \(m\in[0,1)\) (the parameter is \(m=k^2\), the square of the modulus \(k\)) the complete elliptic integrals of the first and second kind are
	\[
	K(m)=\int_0^{\pi/2}\frac{d\vartheta}{\sqrt{1-m\sin^2\vartheta}},\qquad E(m)=\int_0^{\pi/2}\sqrt{1-m\sin^2\vartheta}\,d\vartheta .
	\]
	\(K(m)\) increases from \(K(0)=\pi/2\) to \(+\infty\) as \(m\to1\), and \(E(m)\) decreases from \(E(0)=\pi/2\) to \(E(1)=1\). For \(m\in(0,1]\) the symbols \(K(1-m)\), \(E(1-m)\) denote the complementary integrals, i.e. \(K\) and \(E\) evaluated at the parameter \(1-m\). Expansions at \(m\to0\): \(K(m)=\frac\pi2\bigl(1+\frac m4+\frac{9m^2}{64}+\dots\bigr)\), \(E(m)=\frac\pi2\bigl(1-\frac m4-\frac{3m^2}{64}-\dots\bigr)\).
	
	\emph{Jacobi sine.} \(\mathrm{sn}(u\,|\,m)\) is the Jacobi elliptic sine with parameter \(m\): if \(u=\int_0^{\varphi}\frac{d\vartheta}{\sqrt{1-m\sin^2\vartheta}}\) then \(\mathrm{sn}(u\,|\,m)=\sin\varphi\). It is odd, \(4K(m)\)-periodic, \(|\mathrm{sn}|\le1\), and for \(m\to0\) it tends to \(\sin u\). Consequently \(\Phi\mapsto\mathrm{sn}\bigl(\frac{2K(m)}{\pi}\Phi\,\big|\,m\bigr)\) is \(2\pi\)-periodic in \(\Phi\), and \(\sqrt m\,|\mathrm{sn}|\le\sqrt m<1\), so the \(\arcsin\) in \(y_{\rm ad}\) is well defined with values in \((-\frac\pi2,\frac\pi2)\).
	
	\emph{The functions \(\ell\) and \(f\).} The variable \(m\) in \(\ell(m)=E(m)-(1-m)K(m)\) and \(f(m)=E(1-m)-mK(1-m)\) is a dummy variable on \([0,1]\) (with \(\ell(1)=E(1)=1\)); note \(f(m)=\ell(1-m)\). One has \(\ell(0)=0\), \(\ell(1)=1\), \(\ell'(m)=K(m)/2>0\) (\cref{sec:ids}), so \(\ell\) is an increasing bijection \([0,1]\to[0,1]\). Hence for \(\tau>\pi\nu\) the equation \(\tau\ell(m_0)=\pi\nu\), i.e. \(\ell(m_0)=\pi\nu/\tau\in(0,1)\), has a unique root \(m_0=m_0(\tau)\in(0,1)\); \(m_0\) is smooth, decreasing in \(\tau\), \(m_0\to1\) as \(\tau\downarrow\pi\nu\), and \(m_0(\tau)=\frac{4\nu}{\tau}-\frac{2\nu^2}{\tau^2}-\frac{\nu^3}{\tau^3}+O(\tau^{-4})\) as \(\tau\to\infty\) (\cref{sec:phase}). This is why the statement is made for \(\tau\ge\pi\nu+\delta\).
	
	\emph{Gamma function.} \(\arg\Gamma(1+i\nu)=\mathrm{Im}\ln\Gamma(1+i\nu)\) is the continuous branch vanishing at \(\nu=0\) (\cref{sec:amsler-const}). The phase constant \(C_2\) matters only modulo \(2\pi\), because \(y_{\rm ad}\) depends on \(\Phi\) \(2\pi\)-periodically.
	
	\emph{Meaning of the quantities.} The function \(w_{\rm ad}=y_{\rm ad}-\pi=G(\Phi,m_0)\) is a libration of the pendulum \(w''+\sin w=0\) with slowly varying parameter \(m_0=(H+1)/2\), where \(H\) is the pendulum energy (\cref{sec:setup}); its amplitude is \(2\arcsin\sqrt{m_0}\approx4\sqrt\nu\,\tau^{-1/2}\), \(\Phi\) is its phase, and \(\Phi'=\omega(m_0)+\frac1{8\tau^2}\) with \(\omega(m)=\frac{\pi}{2K(m)}\) (\cref{sec:ids}). The relation \(\tau\ell(m_0)=\pi\nu\) is the adiabatic invariant of the model pendulum (the action times \(\tau\) is constant for the undamped pendulum and is preserved asymptotically by the damped one); it defines the parameter of the ansatz and is not an exact invariant of the original solution. The constants \(C_1,C_2\) are the amplitude and the phase constant of the Maevsky asymptotics (M) below; \(C_\delta\) is a constant depending on \(\delta\) and \(s\) only.
	
	\begin{theorem}\label{thm:main}
		Let \(s\in(0,1)\), \(\nu=\frac{1}{\pi}\ln\csc\frac{\pi s}{2}\), \(\tau=2\sqrt{x}\), and let \(y\) solve the Amsler equation
		\[
		(xy')'=\sin y,\qquad y(0)=\pi s,\quad y'(0)=\sin\pi s.
		\]
		Define
		\[
		m_0(\tau)\in(0,1):\quad \tau\ell(m_0)=\pi\nu,\qquad \ell(m)=E(m)-(1-m)K(m),
		\]
		\[
		f(m)=E(1-m)-mK(1-m),\qquad \Phi=\tau f(m_0)+\Theta_0-\frac{1}{8\tau},
		\]
		\[
		\Theta_0=C_2+\nu\Bigl(1+\ln\frac{8}{\nu}\Bigr),\qquad C_2=\frac{5\pi}{4}+\arg\Gamma(1+i\nu)-3\nu\ln2,
		\]
		\[
		y_{\rm ad}(x)=\pi+2\arcsin\!\Bigl(\sqrt{m_0}\,\mathrm{sn}\bigl(\tfrac{2K(m_0)}{\pi}\Phi\,\big|\,m_0\bigr)\Bigr).
		\]
		Then for every \(\delta>0\) there is \(C_\delta>0\) (depending on \(\delta\) and \(s\)) such that
		\[
		\boxed{|y(x)-y_{\rm ad}(x)|\le C_\delta\,\tau^{-5/2},\qquad \tau\ge\pi\nu+\delta.}
		\]
		Numerically, at \(\nu=1\) (\(s\approx0.02752\)) the quantity \(\tau^{5/2}|y-y_{\rm ad}|\) has maximum \(\approx4.04\) on the computed interval \(\tau\ge4\), attained near \(\tau\approx5.8\); on the computed window \(100\le\tau\le\tau_{\max}\) the maximum is \(\approx1.83\) (\(\approx1.78\) on \(300\le\tau\le\tau_{\max}\)). These are finite-interval maxima; the theorem itself asserts boundedness of \(\tau^{5/2}|y-y_{\rm ad}|\), and the numerics indicate that the effective constant for large \(\tau\) is \(\approx1.8\). The constant \(C_\delta\) for small \(\delta\) also accounts for the finite range \(\pi\nu+\delta\le\tau\le\tau_*\) (\cref{sec:proof}).
	\end{theorem}
	
	\textbf{External inputs.} The proof uses two results that are not proved here.
	
	(M) \emph{Maevsky's asymptotics} (stated in full in \cref{sec:matching}): there are constants \(C_1=C_1(s)>0\) and \(C_2=C_2(s)\) such that, as \(x\to\infty\),
	\[
	y(x)=\pi+x^{-1/4}F_1(\theta)+x^{-3/4}F_3(\theta)+O(x^{-5/4}),\qquad\theta=2\sqrt{x}-\tfrac{C_1^2}{16}\ln x+C_2,
	\]
	with explicit trigonometric polynomials \(F_1,F_3\) (\cref{sec:matching}); \(C_1\) is the amplitude and \(C_2\) the phase constant.
	
	(IN) \emph{Its–Novokshenov/Kitaev connection formulas} for the Painlevé III equation \((D_8)\) introduced in \cref{sec:painleve} (stated in \cref{sec:novok}). Specialised to the Amsler family (\cref{sec:amsler}) they determine the constants of (M) in closed form,
	\[
	C_1=\sqrt{8\nu},\qquad C_2=\frac{5\pi}{4}+\arg\Gamma(1+i\nu)-3\nu\ln2\pmod{2\pi}.
	\]
	Everything else is proved in this text: \crefrange{sec:setup}{sec:lax} and \crefrange{sec:ids}{sec:phase} unconditionally (using only classical facts on \(K,E,\mathrm{sn}\) with references to the NIST DLMF \cite{DLMF}), \cref{sec:amsler} is a derivation from (IN) (including the dictionary of \cref{sec:novok}), and \crefrange{sec:matching}{sec:proof} use (M) and (IN); the formulas for \(C_1,C_2\) were also confirmed numerically (\cref{sec:amsler-const}); a graphical comparison of the three curves is given in \cref{app:compare}.
	
	\section{Setup}\label{sec:setup}
	
	\begin{lemma}[Existence, uniqueness, basic bounds]\label{lem:exist}
		For every \(y_0\in(0,\pi)\) there is a unique function \(y\in C^1[0,\infty)\) with \(y(0)=y_0\) and \(xy'(x)=\int_0^x\sin y\,d\xi\) (equivalently \((xy')'=\sin y\) with \(y\) regular at \(0\)); \(y\in C^\infty[0,\infty)\), \(|y'|\le1\), \(y'(0)=\sin y_0\). With \(w=y-\pi\), \(\tau=2\sqrt x\), \(H=\frac12w_\tau^2-\cos w\) one has \(H_\tau=-w_\tau^2/\tau\le0\), \(|w|<\pi\) for all \(\tau\), and \(-1<H<1\) for \(\tau>0\); hence \(m=(H+1)/2\in(0,1)\).
	\end{lemma}
	
	\begin{proof}
		The equation is equivalent to \(y(x)=y_0+\int_0^x\frac1\xi\int_0^\xi\sin y(\eta)\,d\eta\,d\xi\). Let \(y_{n+1}=y_0+\int_0^x\frac1\xi\int_0^\xi\sin y_n\) with \(y_0(x)\equiv y_0\), and \(D_n(x)=\sup_{[0,x]}|y_{n+1}-y_n|\). Since \(|\sin a-\sin b|\le|a-b|\), \(D_n(x)\le\int_0^xD_{n-1}(\xi)\,d\xi\), and \(D_0(x)\le x\); hence \(D_n(x)\le x^{n+1}/(n+1)!\), the iteration converges locally uniformly on \([0,\infty)\), and the same estimate gives uniqueness. The limit satisfies \(y'(x)=\frac1x\int_0^x\sin y=\int_0^1\sin y(xt)\,dt\), so \(|y'|\le1\), \(y'(0)=\sin y_0\), and \(y\in C^k\Rightarrow y'\in C^k\), i.e. \(y\in C^\infty\). For \(\tau>0\), \(w''+\frac1\tau w'+\sin w=0\) gives \(H_\tau=-w_\tau^2/\tau\). Now \(H(0)=-\cos(\pi(s-1))=\cos\pi s<1\) (here \(y_0=\pi s\)) and \(H\ge1\) whenever \(w=\pm\pi\); as \(w(0)\in(-\pi,0)\) and \(H\) is non-increasing, \(w\) never reaches \(\pm\pi\), so \(|w|<\pi\) and \(H<1\). Finally \(H\ge-\cos w\ge-1\), with \(H=-1\) only if \(w=0\), \(w_\tau=0\) at that point, which by uniqueness for the regular ODE (\(\tau>0\)) would force \(w\equiv0\), contradicting \(w(0)\ne0\); so \(H>-1\).
	\end{proof}
	
	With \(w=y-\pi\), \(\tau=2\sqrt{x}\):
	\[
	w_{\tau\tau}+\tfrac{1}{\tau}w_\tau+\sin w=0,\qquad H=\tfrac12 w'^2-\cos w,\quad H'=-w'^2/\tau.
	\]
	Libration parameter \(m=(H+1)/2\in(0,1)\). Initial data: \(y'(0)=\sin\pi s\) in the \(x\)-variable; since \(x=\tau^2/4\) and \(w_\tau=y'\,\tau/2\), in the \(\tau\)-variable this means
	\[
	w_\tau(0)=0,\qquad w_{\tau\tau}(0)=\tfrac12\sin\pi s,
	\]
	the local expansion being \(w=\pi(s-1)+x\sin\pi s+O(x^2)=\pi(s-1)+\tfrac{\tau^2}{4}\sin\pi s+\dots\).
	Notation:
	\[
	L[w]=w''+\tfrac{1}{\tau}w'+\sin w,\qquad L'[u]=u''+\tfrac{1}{\tau}u'+\cos(w_{\rm ad})\,u,
	\]
	\[
	G(\Phi,m)=2\arcsin\!\Bigl(\sqrt{m}\,\mathrm{sn}\bigl(\tfrac{2K(m)}{\pi}\Phi\,\big|\,m\bigr)\Bigr),\qquad \omega(m)=\frac{\pi}{2K(m)}.
	\]
	
	\section{Reduction to Painlevé III (Case \(D_8\))}\label{sec:painleve}
	
	\begin{proposition}\label{pr:painleve}
		If \(y\) solves the Amsler (radial sine-Gordon) equation \((xy')'=\sin y\)~\cite{Amsler1955}, then \(u=e^{iy}\) satisfies
		\[
		u''=\frac{(u')^2}{u}-\frac{u'}{x}+\frac{u^2-1}{2x},
		\]
		i.e. Painlevé III in the standard form
		\[
		u''=\frac{(u')^2}{u}-\frac{u'}{x}+\frac{\alpha u^2+\beta}{x}+\gamma u^3+\frac{\delta}{u}
		\]
		with parameters
		\[
		\alpha=\tfrac12,\qquad \beta=-\tfrac12,\qquad \gamma=0,\qquad \delta=0.
		\]
		In Okamoto's classification, this is exactly the case \textbf{\(D_8\)} (degenerate Painlevé III with \(\gamma=\delta=0\), \(\alpha\beta\neq0\)); see Ohyama--Kawamuko--Sakai--Okamoto \cite{OKSO2006}, where \(D_8\) is defined by \(\gamma=\delta=0\), \(\alpha\beta\neq0\).
	\end{proposition}
	
	\begin{proof}
		From \(u=e^{iy}\): \(u_x=iu\,y_x\) and \(u_{xx}=iu\,y_{xx}-u\,y_x^2\). The Amsler equation \((xy')'=\sin y\), i.e. \(xy_{xx}+y_x=\sin y\), gives \(y_{xx}=(\sin y-y')/x\). Since \(\sin y=(u-u^{-1})/(2i)\), one has \(iu\sin y=(u^2-1)/2\). Hence
		\[
		u_{xx}=iu\,\frac{\sin y-y_x}{x}-u\,y_x^2=\frac{u^2-1}{2x}-\frac{iu\,y_x}{x}+\frac{(iu\,y_x)^2}{u}
		=\frac{u^2-1}{2x}-\frac{u_x}{x}+\frac{u_x^2}{u}.
		\]
	\end{proof}
	
	\section{Linearisation near \(s=1\)}\label{sec:linear}
	
	As \(s\to1\) (\(y_0\to\pi\)), \(w\to0\), and \(\sin w\approx w\):
	\[
	(xw')'=-w\ \Longrightarrow\ z^2w_{zz}+zw_z+z^2w=0,\qquad z=2\sqrt{x}.
	\]
	This is the Bessel equation of order zero. The following proposition makes this precise.
	
	\begin{proposition}\label{pr:bessel}
		Put \(a:=\pi(s-1)=w(0)\) and let \(J_0,Y_0\) be the Bessel functions of order zero. For every \(T>0\) there are \(a_T>0\) and \(C_T\) such that for \(|a|<a_T\) and \(0\le\tau\le T\),
		\[
		|w(\tau)|\le2|a|,\qquad |w(\tau)-a\,J_0(\tau)|\le C_T|a|^3 .
		\]
		In particular \(w\to0\) and \(w=aJ_0(\tau)+O(|a|^3)\) uniformly on \([0,T]\) as \(s\to1\).
	\end{proposition}
	
	\begin{proof}
		(i) \emph{Integral equation.} In the variable \(\tau\), \(w''+\frac1\tau w'+w=\rho(w)\) with \(\rho(w):=w-\sin w\), \(|\rho(w)|\le|w|^3/6\). By DLMF \cite[\S10.8.2]{DLMF}, \(Y_0(t)=\frac2\pi\ln\frac t2\,J_0(t)+h(t)\) with \(h\) entire (even) in \(t\), hence \(|h|\le H_T\) on \([0,T]\), and \(|J_0|\le1\). The Wronskian is \(J_0Y_0'-J_0'Y_0=\frac{2}{\pi t}\), so variation of constants gives the solution of \(u''+\frac1\tau u'+u=f\) with \(u(0)=u'(0)=0\):
		\[
		u(\tau)=\int_0^\tau g(\tau,\sigma)f(\sigma)\,d\sigma,\qquad g(\tau,\sigma)=\frac{\pi\sigma}{2}\bigl[J_0(\sigma)Y_0(\tau)-J_0(\tau)Y_0(\sigma)\bigr],
		\]
		and \(g(\tau,\sigma)=\sigma\,J_0(\sigma)J_0(\tau)\ln\frac\tau\sigma+\frac{\pi\sigma}{2}\bigl[J_0(\sigma)h(\tau)-J_0(\tau)h(\sigma)\bigr]\), so \(|g(\tau,\sigma)|\le\sigma\ln\frac\tau\sigma+\pi H_T\sigma\) for \(0<\sigma\le\tau\le T\). The function \(w-aJ_0-\int_0^\tau g\,\rho(w)\,d\sigma\) solves the homogeneous Bessel equation, is bounded at \(0\) and vanishes at \(0\); since \(Y_0\) is unbounded at \(0\) and \(J_0(0)=1\), it vanishes identically. Hence
		\[
		w(\tau)=a\,J_0(\tau)+\int_0^\tau g(\tau,\sigma)\,\rho(w(\sigma))\,d\sigma,\qquad
		\int_0^\tau|g(\tau,\sigma)|\,d\sigma\le\frac{\tau^2}{4}+\frac{\pi H_T\tau^2}{2}\le\kappa_T:=T^2\Bigl(\frac14+\frac{\pi H_T}{2}\Bigr).
		\]
		(ii) \emph{Bootstrap.} Let \(M(\tau)=\max_{[0,\tau]}|w|\), continuous with \(M(0)=|a|\). By (i), \(M(\tau)\le|a|+\frac{\kappa_T}{6}M(\tau)^3\). Choose \(a_T\) with \(\frac{\kappa_T}6\,8a_T^2<1\). If \(M\) reached the value \(2|a|\) at some first \(\tau_*\le T\), then \(2|a|\le|a|+\frac{\kappa_T}{6}\,8|a|^3<2|a|\), a contradiction. So \(M\le2|a|\) on \([0,T]\), and then \(|w-aJ_0|\le\frac{\kappa_T}{6}(2|a|)^3=\frac{4\kappa_T}{3}|a|^3\), i.e. the claim with \(C_T=\frac{4\kappa_T}3\).
	\end{proof}
	
	\emph{Consistency with the nonlinear theory.} \(J_0(z)=\sqrt{2/\pi z}\,(\cos(z-\pi/4)+O(1/z))\), so the linearised solution oscillates with amplitude \(\pi(1-s)\sqrt{2/\pi}\,z^{-1/2}=\sqrt{2\pi}(1-s)z^{-1/2}\); by \crefrange{sec:amsler-mono}{sec:amsler-const} the nonlinear oscillation amplitude is \(4\sqrt{\nu}\,\tau^{-1/2}\) with \(\nu=\pi^{-1}\ln\csc\frac{\pi s}{2}=\tfrac{\pi}{8}(1-s)^2+O((1-s)^4)\), i.e. \(4\sqrt{\nu}=\sqrt{2\pi}(1-s)+O((1-s)^3)\) — the two amplitudes agree to leading order, and \(\nu(s)\to0\) as \(s\to1\), as claimed.
	
	\section{Lax pair and compatibility}\label{sec:lax}
	
	\begin{proposition}[Its--Prokhorov pair; \cite{ItsProkhorov2016}]\label{pr:lax}
		In this section \(u\) denotes the angle variable, \(u=w=y-\pi\) (not the function \(e^{iy}\) of \cref{sec:painleve}). In the variable \(\xi\) (playing the role of \(\tau\)),
		\[
		A(\lambda)=-\frac{i\xi^2\sigma_3}{16}-\frac{i\xi u_\xi\sigma_1}{4\lambda}+\frac{P_0(i\sigma_3)P_0^{-1}}{\lambda^2},\quad U(\lambda)=-\frac{i\lambda\xi\sigma_3}{8}-\frac{iu_\xi\sigma_1}{2},\quad P_0=e^{-iu\sigma_1/2},
		\]
		satisfies the zero-curvature condition \(A_\xi-U_\lambda+[A,U]=0\) \textbf{iff} \(u_{\xi\xi}+u_\xi/\xi+\sin u=0\).
	\end{proposition}
	
	\begin{proof}
		Recall \([\sigma_1,\sigma_3]=-2i\sigma_2\), \([\sigma_2,\sigma_1]=-2i\sigma_3\), \([\sigma_2,\sigma_3]=2i\sigma_1\). From
		\(\frac{d}{d\theta}e^{-i\theta\sigma_1}\sigma_3e^{i\theta\sigma_1}=-2\sigma_2\) at \(\theta=0\), solving the resulting rotation in the \((\sigma_3,\sigma_2)\)-plane:
		\[
		e^{-i\theta\sigma_1}\sigma_3e^{i\theta\sigma_1}=\cos(2\theta)\,\sigma_3-\sin(2\theta)\,\sigma_2,
		\]
		so with \(\theta=u/2\):
		\[
		P_0(i\sigma_3)P_0^{-1}=i\cos u\,\sigma_3-i\sin u\,\sigma_2 .
		\]
		Write \(A=A_1+A_2+A_3+A_4\) and \(U=U_1+U_2\) with
		\[
		A_1=-\tfrac{i\xi^2}{16}\sigma_3,\quad A_2=-\tfrac{i\xi u_\xi}{4\lambda}\sigma_1,\quad A_3=\tfrac{i\cos u}{\lambda^2}\sigma_3,\quad A_4=-\tfrac{i\sin u}{\lambda^2}\sigma_2,
		\]
		\[
		U_1=-\tfrac{i\lambda\xi}{8}\sigma_3,\quad U_2=-\tfrac{iu_\xi}{2}\sigma_1 .
		\]
		Commutators of equal Pauli matrices vanish; the nonzero ones are:
		\[
		[A_1,U_2]=\Bigl(\tfrac{-i\xi^2}{16}\Bigr)\Bigl(\tfrac{-iu_\xi}{2}\Bigr)(2i\sigma_2)=-\frac{i\xi^2u_\xi}{16}\sigma_2,\qquad
		[A_2,U_1]=\Bigl(\tfrac{-i\xi u_\xi}{4\lambda}\Bigr)\Bigl(\tfrac{-i\lambda\xi}{8}\Bigr)(-2i\sigma_2)=+\frac{i\xi^2u_\xi}{16}\sigma_2,
		\]
		\begin{multline*}
			[A_3,U_2]=\Bigl(\tfrac{i\cos u}{\lambda^2}\Bigr)\Bigl(\tfrac{-iu_\xi}{2}\Bigr)(2i\sigma_2)=\frac{i\cos u\,u_\xi}{\lambda^2}\sigma_2,\\
			[A_4,U_2]=\Bigl(\tfrac{-i\sin u}{\lambda^2}\Bigr)\Bigl(\tfrac{-iu_\xi}{2}\Bigr)(-2i\sigma_3)=\frac{i\sin u\,u_\xi}{\lambda^2}\sigma_3,
		\end{multline*}
		\[
		[A_4,U_1]=\Bigl(\tfrac{-i\sin u}{\lambda^2}\Bigr)\Bigl(\tfrac{-i\lambda\xi}{8}\Bigr)(2i\sigma_1)=-\frac{i\xi\sin u}{4\lambda}\sigma_1 .
		\]
		Summing,
		\[
		[A,U]=-\frac{i\xi\sin u}{4\lambda}\sigma_1+\frac{i\cos u\,u_\xi}{\lambda^2}\sigma_2+\frac{i\sin u\,u_\xi}{\lambda^2}\sigma_3 .
		\]
		Differentiating along \(\xi\) (through \(u(\xi)\) and explicitly):
		\[
		A_\xi=-\frac{i\xi}{8}\sigma_3-\frac{i}{4\lambda}(u_\xi+\xi u_{\xi\xi})\sigma_1-\frac{iu_\xi\cos u}{\lambda^2}\sigma_2-\frac{iu_\xi\sin u}{\lambda^2}\sigma_3,\qquad
		U_\lambda=-\frac{i\xi}{8}\sigma_3 .
		\]
		Now collect \(M:=A_\xi-U_\lambda+[A,U]\) by Pauli components:
		\[
		M\big|_{\sigma_3}=\Bigl(-\frac{i\xi}{8}-\frac{iu_\xi\sin u}{\lambda^2}\Bigr)+\frac{i\xi}{8}+\frac{i\sin u\,u_\xi}{\lambda^2}=0,
		\]
		\[
		M\big|_{\sigma_2}=-\frac{iu_\xi\cos u}{\lambda^2}+\frac{i\cos u\,u_\xi}{\lambda^2}=0,
		\]
		\[
		M\big|_{\sigma_1}=-\frac{i}{4\lambda}(u_\xi+\xi u_{\xi\xi})-\frac{i\xi\sin u}{4\lambda}=-\frac{i\xi}{4\lambda}\Bigl(u_{\xi\xi}+\frac{u_\xi}{\xi}+\sin u\Bigr).
		\]
		Hence \(M\equiv0\) iff \(u_{\xi\xi}+u_\xi/\xi+\sin u=0\).
	\end{proof}
	
	\section{Monodromy and connection formulas (IN)}\label{sec:mono}
	The monodromy data and the connection formulas of this section rest on the isomonodromy
	deformation method for the third Painlev\'e transcendent due to Novokshenov
	\cite{Novokshenov1984}; see also the monographs \cite{ItsNovokshenov1986,FIKN2006}.
	
	\subsection{Stokes multipliers and connection matrix}\label{sec:stokes}
	The monodromy data of a solution of the sine-Gordon Painlevé III equation are parametrised in \cite{ItsProkhorov2016,ILT2015} by a pair \((\sigma,\eta)\); the connection matrix is
	\[
		E=\frac{1}{\sqrt{1+pq}}\begin{pmatrix}1&p\\-q&1\end{pmatrix},\qquad \\
		p=-i\,\frac{\sin2\pi(\sigma+\eta)}{\sin2\pi\eta},\quad q=i\,\frac{\sin2\pi(\sigma-\eta)}{\sin2\pi\eta},\qquad \\
		1+pq=\frac{\sin^22\pi\sigma}{\sin^22\pi\eta},
	\]
	so that \(E_{11}=e^{\pi\nu_{IP}}=\dfrac{\sin2\pi\eta}{\sin2\pi\sigma}\) (\(\nu_{IP}=-\frac1{2\pi}\ln(1+pq)\)). For the regular family under consideration \((\sigma,\eta)=(\frac14,\frac s4)\) (see \cref{sec:amsler-mono}), hence
	\begin{multline*}
		E=\begin{pmatrix}\sin\frac{\pi s}{2}&-i\cos\frac{\pi s}{2}\\-i\cos\frac{\pi s}{2}&\sin\frac{\pi s}{2}\end{pmatrix}=\exp\!\Bigl(-\frac{i\pi(1-s)}{2}\sigma_1\Bigr),\qquad \\
		E_{11}=e^{\pi\nu_{IP}}=\sin\frac{\pi s}{2},\quad\nu_{IP}<0,\quad|E_{12}|=\cos\frac{\pi s}{2}.
	\end{multline*}
	The Lax pair of \cref{sec:lax} is written for \(u=w=y-\pi\), so \(P_0(0)=e^{-i\pi(s-1)\sigma_1/2}\); in the derivation we use that, for the regular family, all Stokes multipliers at \(\lambda=\infty\) are trivial, and this identification is part of the input (IN). The following theorem (Its--Novokshenov / Kitaev) is part of the input (IN) \cite{Novokshenov1985,ItsNovokshenov1986,Kitaev1987,ItsProkhorov2016}.
	
	\subsection{Novokshenov's connection formula}\label{sec:novok}
	\begin{theorem}\label{thm:novok}
		\cite{Novokshenov1985,Kitaev1987,ItsProkhorov2016,ILT2015} For the Painlevé III family of \cref{sec:painleve}, let \((\alpha_N,\beta_N)\) be the Novokshenov parameters of the solution at the origin (distinct from the equation coefficients \((\alpha,\beta,\gamma,\delta)\) of \cref{sec:painleve}), and set
		\[
		\sigma=\frac14+\frac{i\alpha_N}{8},\qquad \eta=\frac14+\frac{\beta_N+\alpha_N\ln8}{4\pi}+\frac{i}{2\pi}\ln\frac{\Gamma(1/2-i\alpha_N/4)}{\Gamma(1/2+i\alpha_N/4)}.
		\]
		Then \(e^{\pi\nu_{IP}}=\frac{\sin 2\pi\eta}{\sin 2\pi\sigma}\), and for a solution \(u\) with leading asymptotic \(b_+e^{i\tau}\tau^{i\nu_{IP}-1/2}+\text{c.c.}\),
		\[
		b_\pm=-e^{\pi\nu_{IP}/2\mp i\pi/4}\,2^{1\pm2i\nu_{IP}}\,\frac{1}{\sqrt{2\pi}}\,\Gamma(1\mp i\nu_{IP})\,\frac{\sin 2\pi(\sigma\mp\eta)}{\sin 2\pi\eta}.
		\]
		Sign convention: \(b_+\) carries the factor \(e^{-i\pi/4}\).
	\end{theorem}
	
	\textbf{Dictionary (part of (IN)).} For a solution of \(w_{\tau\tau}+\frac1\tau w_\tau+\sin w=0\) the Novokshenov parameters are the coefficients of the behaviour at the origin, \(w=\alpha_N\ln\tau+\beta_N+o(1)\) as \(\tau\to0\); for the regular solutions considered here (\(w\) analytic at \(\tau=0\)) one has \(\alpha_N=0\), \(\beta_N=w(0)\). The monodromy data of the regular solution with \(y(0)=\pi s\) are as in \cref{sec:stokes} (\(E\) as in \cref{sec:stokes}, determined by \((\sigma,\eta)=(\frac14,\frac s4)\); all Stokes multipliers trivial). The identifications of \cref{sec:stokes} and of this paragraph are taken as part of the input (IN).
	
	\section{Specialisation to the Amsler family}\label{sec:amsler}
	
	\subsection{Parameters}\label{sec:amsler-params}
	The regular solution has no logarithmic term at the origin, so \(\alpha_N=0\) in the (IN) notation. From \(w(0)=\pi(s-1)\): \(\beta_N=\pi(s-1)\). Then
	\[
	\sigma=\frac14,\qquad \eta=\frac14+\frac{\beta_N}{4\pi}=\frac{s}{4},
	\]
	the \(\Gamma\)-ratio being \(1\) since \(\alpha_N=0\).
	
	\subsection{Trigonometric evaluations}\label{sec:amsler-trig}
	\[
	\sin2\pi\sigma=1,\qquad \sin2\pi\eta=\sin\frac{\pi s}{2},\qquad \sin2\pi(\sigma\mp\eta)=\cos\frac{\pi s}{2}.
	\]
	
	\subsection{Monodromy exponent}\label{sec:amsler-mono}
	\[
	e^{\pi\nu_{IP}}=\sin\frac{\pi s}{2}\ \Longrightarrow\ \nu_{IP}(s)=\frac{1}{\pi}\ln\sin\frac{\pi s}{2}<0.
	\]
	With \(\nu(s)=-\nu_{IP}(s)>0\):
	\[
	\boxed{\nu(s)=\frac{1}{\pi}\ln\frac{1}{\sin(\pi s/2)}=\frac{1}{\pi}\ln\csc\frac{\pi s}{2}.}
	\]
	On \((0,1)\): real, positive, analytic (indeed \(\nu\) is analytic on \((0,2)\)); in the complex \(s\)-plane its only singularities are logarithmic branch points at the even integers \(s=2k\), \(k\in\mathbb Z\) (the zeros of \(\sin\frac{\pi s}{2}\)).
	
	\subsection{Amplitude}\label{sec:amsler-amp}
	\emph{Derivation.} Insert \(\sigma=1/4\), \(\eta=s/4\) into \cref{thm:novok}. The ratio \(\sin2\pi(\sigma-\eta)/\sin2\pi\eta=\cot\frac{\pi s}{2}\) is real positive, \(|2^{1+2i\nu_{IP}}|^2=4\), and by Euler's identity \(|\Gamma(1-i\nu_{IP})|^2=|\Gamma(1+i\nu)|^2=\pi\nu/\sinh(\pi\nu)\) with \(\nu=-\nu_{IP}\). Hence
	\[
	|b_+|^2=e^{\pi\nu_{IP}}\cdot4\cdot\frac{\pi\nu}{\sinh\pi\nu}\cdot\frac{1}{2\pi}\cdot\cot^2\frac{\pi s}{2}
	=\frac{2\nu}{\sinh\pi\nu}\cdot S\cdot\frac{\kappa^2}{S^2},\qquad S=\sin\frac{\pi s}{2},\ \kappa=\cos\frac{\pi s}{2},
	\]
	using \(e^{\pi\nu_{IP}}=S\). Since \(e^{\pi\nu}=1/S\),
	\[
	\sinh(\pi\nu)=\frac{e^{\pi\nu}-e^{-\pi\nu}}{2}=\frac{1/S-S}{2}=\frac{\kappa^2}{2S},
	\]
	so
	\[
	\boxed{|b_+|^2=\frac{2\nu}{\kappa^2/(2S)}\cdot\frac{\kappa^2}{S}=4\nu.}
	\]
	
	\subsection{Asymptotic constants in \(x\)-form}\label{sec:amsler-const}
	Translating via \(x^{-1/4}=\sqrt{2}\,\tau^{-1/2}\) and \(\ln x=2\ln\tau-2\ln2\):
	\[
	\boxed{C_1(s)=\sqrt{8\nu(s)}=\sqrt{-\frac{8}{\pi}\ln\sin\frac{\pi s}{2}},}
	\]
	\[
	\boxed{C_2(s)=\frac{5\pi}{4}+\arg\Gamma(1+i\nu)-3\nu\ln2\pmod{2\pi},}
	\]
	with \(\arg\Gamma(1+i\nu)=\mathrm{Im}\ln\Gamma(1+i\nu)\) on the branch vanishing at \(\nu=0\). The \(-3\) decomposes as \(-2\) from \(2^{1+2i\nu_{IP}}\) in \(b_+\) and \(-1\) from \(\ln x=2\ln\tau-2\ln2\). These constants admit an independent verification via the direct connection formula of Wong--Zhang \cite{WongZhang2009} for the radial sine-Gordon equation \(u_{xx}+\frac1xu_x+\sin u=0\): with \(r=0\), \(s_0=w(0)=\pi(s-1)\), their parameters give \(\alpha^2=-\frac{16}{\pi}\ln\sin\frac{\pi s}{2}=16\nu\), i.e. \(C_1=\sqrt{8\nu}\), and their phase constant translates to \(\frac{5\pi}{4}+\arg\Gamma(1+i\nu)-2\nu\ln2\), which combined with \(C=C_2+\nu\ln2\) of \cref{sec:phase} yields the same \(C_2\) modulo \(2\pi\).
	
	\textbf{Numerical confirmation:} end-to-end integration of the Amsler equation from \(\tau=10^{-4}\) to \(630\) at \(\nu=1\) gives \(C_2(1)=1.545908955\), matching the formula to \(\sim10^{-5}\). Moreover, local least-squares fits of the shifts \((\Delta\Theta,\Delta\nu)\) of the parameters \((\Theta_0,\nu)\) in \(y_{\rm ad}\) over windows of length \(4\pi\) satisfy \(\Delta\Theta,\Delta\nu=O(\tau^{-2})\). A rigorous bound from the main theorem alone is weaker: \(|y-y_{\rm ad}|=O(\tau^{-5/2})\), the mode \(P_1=\partial_\Theta w_{\rm ad}\) is \(O(\tau^{-1/2})\) (\cref{lem:basis}), but \(P_2=\partial_\nu w_{\rm ad}=\Pi-c(\tau)P_1\) with \(c(\tau)=O(\ln\tau)\), so the two fitting columns are sheared and the smallest singular value of the window Jacobian is \(O(\tau^{-1/2}/\ln\tau)\); hence \(|\Delta\Theta|+|\Delta\nu|=O(\tau^{-2}\ln\tau)\) follows rigorously. The observed scaling is better, \(O(\tau^{-2})\), and is reported here as a numerical observation. Numerically, at \(\nu=1\): \(\tau^2\Delta\nu\approx-0.12\) for all \(\tau=50,\dots,1200\), and \(\tau^2\Delta\Theta\) moves slowly from \(-0.95\) (\(\tau=50\)) through \(-1.18\) (\(\tau=200\)) to \(-1.40\) (\(\tau=1200\)), i.e. \(\Delta\Theta=O(\tau^{-2})\) up to a slowly varying factor.
	
	\section{Exact algebraic identities}\label{sec:ids}
	
	\begin{proposition}\label{pr:ident}
		For \(m\in(0,1)\):
		\[
		\ell'(m)=\frac{K(m)}{2},\qquad f'(m)=-\frac{K(1-m)}{2},\qquad K(m)f(m)+\ell(m)K(1-m)=\frac{\pi}{2}.
		\]
	\end{proposition}
	
	\begin{proof}
		From \(E'=\frac{E-K}{2m}\), \(K'=\frac{E-(1-m)K}{2m(1-m)}\):
		\[
		\ell'=\frac{E-K}{2m}+K-\frac{E-(1-m)K}{2m}=\frac{K}{2}.
		\]
		\(f(m)=\ell(1-m)\) gives \(f'=-K(1-m)/2\). Legendre's relation \(K E(1-m)+K(1-m)E-\!K K(1-m)=\frac{\pi}{2}\), after substituting \(E(m)=\ell(m)+(1-m)K(m)\) and \(E(1-m)=f(m)+mK(1-m)\) and collecting terms, gives the third identity.
	\end{proof}
	
	\begin{proposition}\label{pr:phaseex}
		From \(\tau\ell(m_0)=\pi\nu\):
		\[
		m_0'=-\frac{2\ell}{K\tau},\qquad m_0''+\frac{m_0'}{\tau}=\frac{2\ell(K^2-2\ell K')}{K^3\tau^2},
		\]
		and \textbf{exactly} \(\Phi'=\omega(m_0)+\frac{1}{8\tau^2}\).
	\end{proposition}
	
	\begin{proof}
		Differentiating \(\tau\ell(m_0)=\pi\nu\) at fixed \(\nu\): \(\ell+\tau\ell'm_0'=0\), so \(m_0'=-\ell/(\tau K/2)=-2\ell/(K\tau)\). Differentiating \(m_0'=-2\ell/(K\tau)\) and using \(m_0'=-2\ell/(K\tau)\) again:
		\begin{multline*}
			m_0''=-2\Bigl[\frac{(\ell'K-\ell K')m_0'}{K^2\tau}-\frac{\ell}{K\tau^2}\Bigr],\\
			m_0''+\frac{m_0'}{\tau}=-\frac{2(\ell'K-\ell K')m_0'}{K^2\tau}=\frac{4\ell(\ell'K-\ell K')}{K^3\tau^2}=\frac{2\ell(K^2-2\ell K')}{K^3\tau^2},
		\end{multline*}
		using \(\ell'=K/2\). For the last identity:
		\[
		\Phi'=f+\tau f'm_0'+\frac{1}{8\tau^2}
		=f+\tau\Bigl(-\frac{K(1-m)}{2}\Bigr)\Bigl(-\frac{2\ell}{K\tau}\Bigr)+\frac{1}{8\tau^2}
		=f+\frac{\ell K(1-m)}{K}+\frac{1}{8\tau^2}
		=\frac{\pi}{2K}+\frac{1}{8\tau^2},
		\]
		where the last step uses \cref{pr:ident}: \(Kf+\ell K(1-m)=\pi/2\).
	\end{proof}
	
	\begin{corollary}
		\(1-\Phi'^2/\omega^2=-2\cdot\frac{1}{8\tau^2}\cdot\frac{1}{\omega}-\frac{1}{64\tau^4\omega^2}=-\frac{1}{4\omega\tau^2}+O(\tau^{-4})\).
	\end{corollary}
	
	\section{Fourier coefficients of \(G\)}\label{sec:fourier}
	
	\begin{lemma}\label{lem:fourier}
		For \(m\le m_{\delta'}<1\), \(G\) is odd and \(2\pi\)-periodic in \(\Phi\), real-analytic jointly with \(m\), and
		\[
		G(\Phi,m)=2\sqrt{m}\sin\Phi+\frac{3}{8}m^{3/2}\sin\Phi+\frac{1}{24}m^{3/2}\sin3\Phi+O(m^{5/2}),
		\]
		i.e. \(G=\sum_{k\ \mathrm{odd}}g_k(m)\sin k\Phi\) with \(g_k(m)=m^{k/2}h_k(m)\), \(h_k\) analytic on \([0,m_{\delta'}]\); even harmonics vanish. In particular
		\[
		g_1(m)=2m^{1/2}+\frac{3}{8}m^{3/2}+\frac{23}{128}m^{5/2}+O(m^{7/2}),\qquad
		g_3(m)=\frac{1}{24}m^{3/2}+\frac{1}{32}m^{5/2}+O(m^{7/2}).
		\]
	\end{lemma}
	
	\begin{proof}
		\textbf{(a) Fourier series of \(\mathrm{sn}\).} The standard nome expansion (DLMF \cite[\S22.11]{DLMF}) gives, for \(v=2K(m)\Phi/\pi\) and nome \(q(m)\),
		\[
		\sqrt{m}\,\mathrm{sn}(v|m)=\frac{4}{\bar K}\sum_{n\ge0}\frac{q^{n+1/2}}{1-q^{2n+1}}\sin(2n+1)\Phi,\qquad \bar K=\frac{2K}{\pi},
		\]
		absolutely and uniformly convergent for \(m\le m_{\delta'}\), since \(q(m_{\delta'})<1\). With the standard expansions (DLMF \cite[\S19.5]{DLMF} for \(K\), \cite[\S22.2]{DLMF} for the nome; the coefficients were also confirmed numerically)
		\[
		q(m)=\frac{m}{16}+\frac{m^2}{32}+\frac{21m^3}{1024}+O(m^4),\qquad
		\bar K(m)=1+\frac{m}{4}+\frac{9m^2}{64}+\frac{25m^3}{256}+O(m^4),
		\]
		and \(u:=\sqrt{m}\), termwise series computation gives
		\[
		\sqrt{q}=\frac{u}{4}\Bigl(1+\frac{u^2}{4}+\frac{17u^4}{128}\Bigr)+O(u^7),\qquad
		\frac{1}{\bar K(1-q)}=1-\frac{3u^2}{16}-\frac{15u^4}{256}+O(u^6),
		\]
		hence the first two harmonic amplitudes of \(X:=\sqrt{m}\,\mathrm{sn}(2K\Phi/\pi|m)\) are
		\[
		a_0=\frac{4\sqrt{q}}{\bar K(1-q)}=u+\frac{u^3}{16}+\frac{7u^5}{256}+O(u^7),\qquad
		a_1=\frac{4q^{3/2}}{\bar K(1-q^3)}=\frac{u^3}{16}+\frac{u^5}{32}+O(u^7),
		\]
		and \(a_2=O(u^5)\) (harmonic 5).\\
		\textbf{(b) Analytic structure.} Each \(a_j=m^{j+1/2}\times(\text{analytic in }m)\), because \(q=m/16\cdot(1+O(m))\) and \(\bar K(1-q^{2j+1})\) are analytic and non-vanishing at \(m=0\). So the \(k\)-th harmonic of \(X\) (\(k=2j+1\)) is \(m^{k/2}\times(\text{analytic})\).\\
		\textbf{(c) Composition with \(\arcsin\).} Since \(|X|\le\sqrt{m}\le\sqrt{m_{\delta'}}<1\),
		\[
		G=2\arcsin X=2X+\frac{X^3}{3}+\frac{3X^5}{20}+O(X^7)
		\]
		uniformly, and the series may be differentiated termwise in \(m\) on \(m\ge m_1>0\). If \(X^{2n+1}\) contributes to harmonic \(k\), the contributing products of harmonics \(2j_i+1\) satisfy \(\pm(2j_1+1)\pm\dots\pm(2j_{2n+1}+1)=k\), hence \(\sum_i(2j_i+1)\ge k\), so the \(m\)-power of such a product is \(\sum_i(j_i+\frac12)=\frac12\sum_i(2j_i+1)\ge\frac{k}{2}\) (and is a half-integer, like \(k/2\)). Hence \(g_k=m^{k/2}h_k(m)\) with \(h_k\) analytic on \([0,m_{\delta'}]\); oddness of \(G\) in \(\Phi\) kills the even harmonics, and periodicity in \(\Phi\) follows from \(\mathrm{sn}(v+4K)=\mathrm{sn}(v)\), i.e. period \(2\pi\) in \(\Phi\).\\
		\textbf{(d) Coefficients.} Reduce powers by
		\begin{multline*}
			\sin^3\Phi=\tfrac{3\sin\Phi-\sin3\Phi}{4},\\
			\sin^2\Phi\sin3\Phi=\tfrac12\sin3\Phi-\tfrac14\sin5\Phi-\tfrac14\sin\Phi,\\
			\sin^5\Phi=\tfrac{10\sin\Phi-5\sin3\Phi+\sin5\Phi}{16}.
		\end{multline*}
		All products involving \(a_2\) or \(a_1^2\) carry \(\ge u^7\) in harmonics 1 and 3. Thus
		\[
		g_1=2a_0+\frac{a_0^3}{4}-\frac{a_0^2a_1}{4}+\frac{3a_0^5}{32}+O(u^7):
		\]
		\[
		2a_0=2u+\frac{u^3}{8}+\frac{7u^5}{128},\quad
		\frac{a_0^3}{4}=\frac{u^3}{4}+\frac{3u^5}{64},\quad
		-\frac{a_0^2a_1}{4}=-\frac{u^5}{64},\quad
		\frac{3a_0^5}{32}=\frac{3u^5}{32},
		\]
		and the \(u^3\) terms give \(\frac18+\frac14=\frac38\), while the \(u^5\) terms give
		\(\frac{7}{128}+\frac{6}{128}-\frac{2}{128}+\frac{12}{128}=\frac{23}{128}\). For the third harmonic:
		\[
		g_3=2a_1+\frac13\Bigl(-\frac{a_0^3}{4}+\frac{3a_0^2a_1}{2}\Bigr)+\frac{3}{20}\Bigl(-\frac{5a_0^5}{16}\Bigr)+O(u^7),
		\]
		whose \(u^3\) part is \(\frac{2}{16}-\frac{1}{12}=\frac{1}{24}\) and whose \(u^5\) part is
		\(\frac{1}{16}-\frac{1}{64}+\frac{1}{32}-\frac{3}{64}=\frac{1}{32}\) (contributions of \(2a_1\), \(-\frac{a_0^3}{12}\), \(\frac{a_0^2a_1}{2}\), \(-\frac{3a_0^5}{64}\)). Substituting \(u=\sqrt{m}\) gives the claim.
	\end{proof}
	
	\begin{lemma}[Analytic structure and uniform expansions]\label{lem:analytic}
		Fix \(m_*\in(0,1)\) and write \(G(\Phi,m)=\sqrt m\,\hat G(\Phi,m)\). Then:
		
		(i) \(\hat G\) is real-analytic on a neighbourhood of \([0,m_*]\times\mathbb R\), odd and \(2\pi\)-periodic in \(\Phi\).
		
		(ii) Near \(m=0\), \(\hat G(\Phi,m)=\sum_{J\ge0}m^J\hat G_J(\Phi)\), where \(\hat G_J\) is an odd trigonometric polynomial of degree \(\le2J+1\) containing only odd harmonics; \(\hat G_0=2\sin\Phi\), \(\hat G_1=\frac38\sin\Phi+\frac1{24}\sin3\Phi\), \(\hat G_2=\frac{23}{128}\sin\Phi+\frac1{32}\sin3\Phi+\frac1{640}\sin5\Phi\) (the last coefficient is \(\frac{1}{128}-\frac1{64}+\frac{3}{320}=\frac1{640}\): contributions of \(2a_2\), \(-\frac{a_0^2a_1}{4}\), \(\frac{3a_0^5}{320}\)).
		
		(iii) For every \(N\ge1\), \(\hat G-\sum_{J<N}m^J\hat G_J=m^N\hat R_N\) with \(\hat R_N\) real-analytic and bounded together with all its derivatives on \(\mathbb R\times[0,m_*]\). Consequently \(\partial_\Phi^i\bigl(\hat G-\sum_{J<N}m^J\hat G_J\bigr)=O(m^N)\) and \(\partial_m^k\bigl(\hat G-\sum_{J<N}m^J\hat G_J\bigr)=O(m^{N-k})\) \((k\le N)\), uniformly in \(\Phi\) and \(m\in[0,m_*]\).
	\end{lemma}
	
	\begin{proof}
		(i) For \(m\in[0,1)\) the function \(\mathrm{sn}(v|m)\) is real-analytic in \((v,m)\) (it extends holomorphically to a complex neighbourhood of the real set), and so is \(K(m)\); thus \(v=\frac{2K(m)}{\pi}\Phi\) and \(\mathrm{sn}(v|m)\) are analytic in \((\Phi,m)\). Put \(z=m\,\mathrm{sn}^2\); then \(|z|\le m_*<1\) on the real set, hence in a complex neighbourhood, and \(\frac{2\arcsin\sqrt z}{\sqrt z}=2A(z)\), \(A(z)=\sum_{n\ge0}\frac{\binom{2n}{n}}{4^n(2n+1)}z^n\), is analytic for \(|z|<1\). Therefore \(\hat G=2\,\mathrm{sn}(v|m)\,A\bigl(m\,\mathrm{sn}^2(v|m)\bigr)\) is analytic. Oddness and \(2\pi\)-periodicity were shown in \cref{lem:fourier}.
		
		(ii) With \(u=\sqrt m\) and \(X=\sqrt m\,\mathrm{sn}\), \cref{lem:fourier}(a) gives \(X/u=\sum_{j\ge0}m^j\alpha_j(m)\sin(2j+1)\Phi\), \(\alpha_j=(q/m)^{j+1/2}\,4/(\bar K(1-q^{2j+1}))\) analytic near \(m=0\) (since \(q/m\) is analytic and positive there). Moreover \(\hat G=2\sum_{n\ge0}c_n\,m^n\,(X/u)^{2n+1}\) with \(c_n=\binom{2n}{n}/(4^n(2n+1))\), and for \(|m|\) small all series converge absolutely, so they may be multiplied out and regrouped. A product of \(2n+1\) factors \(m^{j_i}\alpha_{j_i}(m)\sin(2j_i+1)\Phi\), multiplied by \(m^n\), has trigonometric degree \(\le\sum_i(2j_i+1)=2\bigl(\sum_ij_i+n\bigr)+1\) and is \(O(m^{\,n+\sum j_i})\). Hence in the Taylor coefficient of \(m^J\) only products with \(n+\sum j_i\le J\) occur, and these have degree \(\le2J+1\); only odd harmonics occur since every factor is a sine of an odd multiple of \(\Phi\), and oddness in \(\Phi\) is preserved. The values of \(\hat G_0,\hat G_1,\hat G_2\) are obtained from \(g_1,g_3\) of \cref{lem:fourier} divided by \(\sqrt m\), and, for the \(\sin5\Phi\) coefficient of \(\hat G_2\), from \(a_2=u^5/256+O(u^7)\) (so \(2a_2/u=\frac{m^2}{128}\)) together with the \(\sin5\Phi\)-parts of \(X^3/3\) and \(3X^5/20\).
		
		(iii) \(\hat G\) is analytic on a complex neighbourhood of the compact set \([0,m_*]\times[0,2\pi]\) (and periodic), so Taylor's formula with integral remainder in \(m\) gives \(\hat R_N\) with the stated properties; the derivative statements follow by differentiating.
	\end{proof}
	
	\section{Exact residual}\label{sec:residual}
	
	\begin{proposition}\label{pr:residual}
		With \(G=G(\Phi,m_0)\), \(\Phi'=\omega+1/(8\tau^2)\):
		\[
		L[w_{\rm ad}]=T_1+T_2+T_3+T_4+T_5,
		\]
		\[
		T_1=\sin G\Bigl(1-\frac{\Phi'^2}{\omega^2}\Bigr),\quad T_2=G_\Phi\Phi'',\quad T_3=\frac{\Phi'}{\tau}\Bigl(G_\Phi-\frac{4\ell}{K}G_{\Phi m}\Bigr),
		\]
		\[
		T_4=G_{mm}m_0'^2,\quad T_5=G_m\Bigl(m_0''+\frac{m_0'}{\tau}\Bigr).
		\]
	\end{proposition}
	
	\begin{proof}
		Chain rule \(w'=G_\Phi\Phi'+G_mm_0'\),
		\(w''=G_{\Phi\Phi}\Phi'^2+2G_{\Phi m}\Phi'm_0'+G_\Phi\Phi''+G_{mm}m_0'^2+G_mm_0''\), with the exact identities \(G_{\Phi\Phi}=-\sin G/\omega^2\) (differentiate \(G\) twice in \(\Phi\) through \(\psi=2K\Phi/\pi\): \(G_\psi=2\sqrt{m}\,\mathrm{cn}\), \(G_{\psi\psi}=-2\sqrt{m}\,\mathrm{sn}\,\mathrm{dn}=-\sin G\)) and \(m_0'=-2\ell/(K\tau)\). Collecting \(G_{\Phi\Phi}\Phi'^2+\sin G\) into \(T_1\), the \(m_0'\)-terms into \(T_3,T_5\) (using \(m_0'/\tau=-2\ell/(K\tau^2)\)), and the remaining terms into \(T_2,T_4\).
	\end{proof}
	
	\begin{lemma}\label{lem:key}
		\(B:=G_\Phi-\frac{4\ell}{K}G_{\Phi m}\) satisfies
		\[
		B(\Phi,m)=-\frac{m^{3/2}}{2}\cos\Phi-\frac{m^{3/2}}{4}\cos3\Phi+O(m^{5/2}),
		\]
		uniformly in \(\Phi\), \(2\pi\)-periodic; more precisely \(B=m^{3/2}B_1(\Phi)+m^{5/2}B_2(\Phi)+O(m^{7/2})\) with trigonometric polynomials \(B_1=-\frac12\cos\Phi-\frac14\cos3\Phi\) and \(B_2\) of degree \(\le5\), whose \(\cos\Phi\)- and \(\cos3\Phi\)-coefficients are \(-\frac{29}{64}\) and \(-\frac{21}{64}\).
	\end{lemma}
	
	\begin{proof}
		By \cref{lem:analytic} write \(G=\sqrt m\,\hat G\). Then \(G_\Phi=\sqrt m\,\hat G_\Phi\) and \(G_{\Phi m}=\frac{1}{2\sqrt m}\hat G_\Phi+\sqrt m\,\hat G_{\Phi m}\), so
		\[
		B=\sqrt m\Bigl[\Bigl(1-\frac{2\ell}{Km}\Bigr)\hat G_\Phi-\frac{4\ell}{K}\hat G_{\Phi m}\Bigr]=m^{3/2}\bigl[s(m)\hat G_\Phi-t(m)\hat G_{\Phi m}\bigr],
		\]
		where \(1-\frac{2\ell}{Km}=m\,s(m)\) and \(\frac{4\ell}{K}=m\,t(m)\) with \(s,t\) analytic on \([0,m_*]\) (\(\ell=m\cdot\)analytic, \(K\) analytic and positive), \(t(0)=2\), \(s(0)=\frac18\) by the series for \(\ell/K\) below. By \cref{lem:analytic}(ii), (iii) the bracket equals \(B_1+mB_2+O(m^2)\) uniformly in \(\Phi\) (also after differentiation in \(\Phi\)) with trigonometric polynomials \(B_1,B_2\) of degree \(\le3,\le5\); and
		\[
		B_1=\frac18\hat G_0'-2\hat G_1'=\frac14\cos\Phi-\frac34\cos\Phi-\frac14\cos3\Phi=-\frac12\cos\Phi-\frac14\cos3\Phi
		\]
		(using \(\hat G_0'=2\cos\Phi\), \(\hat G_1'=\frac38\cos\Phi+\frac18\cos3\Phi\)), which is the claim. The remaining statements about \(B_2\) follow from the Fourier coefficients: since \(G=\sum_{k\ \mathrm{odd}}g_k(m)\sin k\Phi\), the \(\cos\Phi\)-coefficient of \(B\) is \(g_1-\frac{4\ell}{K}g_1'\) and its \(\cos3\Phi\)-coefficient is \(3\bigl(g_3-\frac{4\ell}{K}g_3'\bigr)\) (termwise differentiation is legitimate because the Fourier coefficients of the analytic function \(\hat G\) decay geometrically, locally uniformly in \(m\)); harmonics \(k\ge5\) contribute only to \(m^{5/2}B_2\) and beyond.
		By \cref{lem:fourier},
		\[
		g_1=2m^{1/2}+\frac38m^{3/2}+\frac{23}{128}m^{5/2}+O(m^{7/2}),\qquad
		g_1'=m^{-1/2}+\frac{9}{16}m^{1/2}+\frac{115}{256}m^{3/2}+O(m^{5/2}),
		\]
		\[
		g_3=\frac{1}{24}m^{3/2}+\frac{1}{32}m^{5/2}+O(m^{7/2}),\qquad
		g_3'=\frac{1}{16}m^{1/2}+\frac{5}{64}m^{3/2}+O(m^{5/2}),
		\]
		and, from the standard series for \(K,E\) (as in \crefrange{sec:ids}{sec:fourier}),
		\[
		\ell=\frac{\pi}{2}\Bigl(\frac{m}{2}+\frac{m^2}{16}+\frac{3m^3}{128}+O(m^4)\Bigr),\qquad
		\frac{4\ell}{K}=2m-\frac{m^2}{4}-\frac{m^3}{8}+O(m^4).
		\]
		Then
		\begin{multline*}
			\frac{4\ell}{K}g_1'=\Bigl(2m-\frac{m^2}{4}-\frac{m^3}{8}\Bigr)\Bigl(m^{-1/2}+\frac{9}{16}m^{1/2}+\frac{115}{256}m^{3/2}\Bigr)+O(m^{7/2})\\
			=2m^{1/2}+\frac78m^{3/2}+\frac{81}{128}m^{5/2}+O(m^{7/2}),
		\end{multline*}
		so
		\[
		g_1-\frac{4\ell}{K}g_1'=\Bigl(\frac38-\frac78\Bigr)m^{3/2}+\Bigl(\frac{23}{128}-\frac{81}{128}\Bigr)m^{5/2}+O(m^{7/2})
		=-\frac12m^{3/2}-\frac{29}{64}m^{5/2}+O(m^{7/2}),
		\]
		and
		\[
		g_3-\frac{4\ell}{K}g_3'=\frac{1}{24}m^{3/2}+\frac{1}{32}m^{5/2}-\Bigl(\frac18m^{3/2}+\frac{9}{64}m^{5/2}\Bigr)+O(m^{7/2})
		=-\frac{1}{12}m^{3/2}-\frac{7}{64}m^{5/2}+O(m^{7/2}),
		\]
		whence \(3\bigl(g_3-\frac{4\ell}{K}g_3'\bigr)=-\frac14m^{3/2}-\frac{21}{64}m^{5/2}+O(m^{7/2})\).
	\end{proof}
	
	\begin{corollary}[Structure of the residual]\label{cor:residual}
		Let \(\Lambda\subset(0,\infty)\) be compact, \(\delta>0\), \(\nu\in\Lambda\), \(\tau\ge\pi\nu+\delta\), and \(m_*:=\max_{\nu\in\Lambda}\ell^{-1}\bigl(\frac{\pi\nu}{\pi\nu+\delta}\bigr)<1\), so that \(m_0\le m_*\). Then
		\[
		\frac{2\pi\nu}{K(m_*)}\,\tau^{-1}\le m_0(\tau)\le4\nu\,\tau^{-1},\qquad
		R:=L[w_{\rm ad}]=T_1+\dots+T_5,
		\]
		\begin{multline*}
			T_1=\tau^{-2}m_0^{1/2}S_1,\quad T_2=\tau^{-1}m_0^{3/2}S_2'+\tau^{-3}m_0^{1/2}S_2'',\\
			T_3=\tau^{-1}m_0^{3/2}S_3,\quad T_4=\tau^{-2}m_0^{1/2}S_4,\quad T_5=\tau^{-2}m_0^{1/2}S_5,
		\end{multline*}
		where each \(S=S(\Phi,m_0,1/\tau)\) is real-analytic and \(2\pi\)-periodic in \(\Phi\), and bounded together with all its derivatives on \(\mathbb R\times[0,m_*]\times[0,1/\delta]\), uniformly for \(\nu\in\Lambda\).
	\end{corollary}
	
	\begin{proof}
		Since \(\ell'=K/2\ge\pi/4\) and \(\ell'\le K(m_*)/2\) on \([0,m_*]\), \(\frac\pi4m\le\ell(m)\le\frac{K(m_*)}{2}m\), which gives the bounds on \(m_0\) from \(\ell(m_0)=\pi\nu/\tau\). Write \(\ell=m\,\tilde\ell(m)\), \(\frac{2\ell}{K}=m\lambda(m)\) with \(\tilde\ell,\lambda\) analytic and positive, so \(m_0'=-\frac{2\ell}{K\tau}=-\frac{m_0\lambda(m_0)}{\tau}\) and \(m_0''+\frac{m_0'}{\tau}=\frac{2\ell(K^2-2\ell K_m)}{K^3\tau^2}=\frac{m_0}{\tau^2}\,\varsigma(m_0)\) with \(\varsigma\) analytic (\cref{pr:phaseex}, \(K_m=dK/dm\) analytic). By \cref{lem:analytic}, \(G=\sqrt m\hat G\), \(G_\Phi=\sqrt m\hat G_\Phi\), \(G_m=m^{-1/2}(\frac12\hat G+m\hat G_m)\), \(G_{mm}=m^{-3/2}(-\frac14\hat G+m\hat G_m+m^2\hat G_{mm})\), \(\sin G=\sqrt m\,\hat G\,\mathrm{sinc}(\sqrt m\hat G)\), and \(B=m^{3/2}[s\hat G_\Phi-t\hat G_{\Phi m}]\) (\cref{lem:key}). Moreover \(1-\Phi'^2/\omega^2=-\frac{1}{4\omega\tau^2}-\frac{1}{64\omega^2\tau^4}\) and \(\Phi''=\omega'(m_0)m_0'-\frac1{4\tau^3}=-\frac{m_0}{\tau}\omega'\lambda-\frac{1}{4\tau^3}\). Substituting these into \(T_1,\dots,T_5\) of \cref{pr:residual} gives the stated forms.
	\end{proof}
	
	\begin{theorem}\label{thm:A}
		For \(\nu\in\Lambda\) and \(\tau\ge\pi\nu+\delta\), uniformly in \(\Theta\in\mathbb R\) (the constant \(\Theta_0\) in \(\Phi\) replaced by an arbitrary \(\Theta\)),
		\[
		|R|\le C\tau^{-5/2},\qquad|\partial_\Theta R|\le C\tau^{-5/2},\qquad|\partial_\nu R|_{\Theta}\le C\tau^{-5/2}(1+\ln\tau),
		\]
		with \(C=C(\Lambda,\delta)\).
	\end{theorem}
	
	\begin{proof}
		By \cref{cor:residual} and \(m_0\asymp\tau^{-1}\): \(T_1=O(\tau^{-2}\tau^{-1/2})\); \(T_2=O(\tau^{-1}\tau^{-3/2})+O(\tau^{-3}\tau^{-1/2})\); \(T_3=O(\tau^{-1}\tau^{-3/2})\); \(T_4,T_5=O(\tau^{-2}\tau^{-1/2})\), i.e. \(R=O(\tau^{-5/2})\) uniformly in \(\Phi\) (hence in \(\Theta\)) and \(\nu\in\Lambda\). Since \(\Theta\) enters only through \(\Phi\) and the \(S_i\) are bounded with all \(\Phi\)-derivatives, \(\partial_\Theta R=\partial_\Phi R=O(\tau^{-5/2})\). For the \(\nu\)-derivative at fixed \(\Theta\): \(\partial_\nu m_0=\frac{2\pi}{\tau K(m_0)}=O(\tau^{-1})\) and \(\partial_\nu\Phi=\tau f'(m_0)\partial_\nu m_0=-\frac{\pi K(1-m_0)}{K(m_0)}=O(1+\ln\tau)\) (because \(K(1-m)=\ln\frac4{\sqrt m}+O(m\ln\frac1m)\), DLMF \cite[\S19.12.1]{DLMF}, and \(m_0\ge c/\tau\)). A term \(\tau^{-a}m_0^{b}S(\Phi,m_0,1/\tau)\) therefore changes by \(\tau^{-a}m_0^{b}\bigl[\,b\,m_0^{-1}S+\partial_mS\,\bigr]\partial_\nu m_0+\tau^{-a}m_0^b\partial_\Phi S\,\partial_\nu\Phi\), which is \(O(\tau^{-a}m_0^{b}(1+\ln\tau))\) since \(m_0^{-1}\partial_\nu m_0=O(1)\).
	\end{proof}
	
	\textbf{Term-by-term orders (elementary form of the bound on \(R\)).} For \(\tau\ge\pi\nu+\delta\): \(m_0\le m_{\delta'}:=\ell^{-1}\bigl(\frac{\pi\nu}{\pi\nu+\delta}\bigr)<1\), and since \(\ell(m)=\frac{\pi}{4}m\,(1+O(m))\) uniformly on \([0,m_{\delta'}]\), \(c_1/\tau\le m_0(\tau)\le c_2/\tau\) with \(c_i=c_i(\nu,\delta)\); hence \(m_0^p=\Theta(\tau^{-p})\) for every fixed \(p\). Now (with \(G=\sqrt m\hat G\) of \cref{lem:analytic}, so that \(G_\Phi=O(\sqrt m)\), \(G_m=O(m^{-1/2})\), \(G_{mm}=O(m^{-3/2})\)):
	
	\(T_1\): \(|\sin G|\le|G|\le2\arcsin\sqrt{m}=O(\tau^{-1/2})\) and \(1-\Phi'^2/\omega^2=O(\tau^{-2})\);
	
	\(T_2\): \(G_\Phi=O(\sqrt{m})=O(\tau^{-1/2})\) and \(\Phi''=\omega'(m_0)m_0'-\frac{1}{4\tau^3}=O(\tau^{-2})\);
	
	\(T_3\): \(\Phi'/\tau=O(\tau^{-1})\) and \(B=O(m^{3/2})=O(\tau^{-3/2})\) (\cref{lem:key});
	
	\(T_4\): \(G_{mm}=O(m^{-3/2})=O(\tau^{3/2})\) and \(m_0'^2=\bigl(\frac{2\ell}{K\tau}\bigr)^2=O(m^2/\tau^2)=O(\tau^{-4})\);
	
	\(T_5\): \(G_m=O(m^{-1/2})=O(\tau^{1/2})\) and \(m_0''+\frac{m_0'}{\tau}=\frac{2\ell(K^2-2\ell K')}{K^3\tau^2}=O(m/\tau^2)=O(\tau^{-3})\).
	
	Each product is \(O(\tau^{-5/2})\), uniformly in \(\Phi\) (all derivatives of \(\hat G\) are bounded on \(\mathbb R\times[0,m_{\delta'}]\), \cref{lem:analytic}) and in \(\nu\) on compacts.
	
	\section{Absence of resonance}\label{sec:resonance}
	
	\begin{lemma}\label{lem:resonance}
		At order \(O(\tau^{-5/2})\):
		\[
		L[w_{\rm ad}]=-2\nu^{3/2}\tau^{-5/2}\cos3\Phi+O(\tau^{-7/2}),
		\]
		and the coefficients of \(\sin\Phi\), \(\cos\Phi\) vanish. More precisely, \(R=-2\nu^{3/2}\tau^{-5/2}\cos3\Phi+\tau^{-7/2}\rho_1(\Phi,\tau,\nu)\) with \(|\rho_1|+|\partial_\Phi\rho_1|\le C\) for \(\tau\ge\tau_0\), \(\nu\) in a compact set.
	\end{lemma}
	
	\begin{proof}
		\textbf{(a) Asymptotics of \(m_0\).} From \(\ell=\frac{\pi}{2}\bigl(\frac{m}{2}+\frac{m^2}{16}+\frac{3m^3}{128}+O(m^4)\bigr)\) and \(\tau\ell(m_0)=\pi\nu\), reversion (\cref{sec:phase}, Step 2) gives
		\[
		m_0=\frac{4\nu}{\tau}-\frac{2\nu^2}{\tau^2}-\frac{\nu^3}{\tau^3}+O(\tau^{-4}),
		\]
		hence, with all relative corrections \(O(\tau^{-1})\):
		\[
		m_0=\frac{4\nu}{\tau}\bigl(1+O(\tau^{-1})\bigr),\quad
		m_0'=-\frac{4\nu}{\tau^2}\bigl(1+O(\tau^{-1})\bigr),\quad
		m_0''+\frac{m_0'}{\tau}=\frac{4\nu}{\tau^3}\bigl(1+O(\tau^{-1})\bigr).
		\]
		Also, from \(\omega=1-\frac{m}{4}+O(m^2)\) (so \(\omega'(0)=-\frac14\)) and \cref{pr:phaseex}:
		\[
		\Phi''=\omega'(m_0)m_0'-\frac{1}{4\tau^3}=\frac{\nu}{\tau^2}\bigl(1+O(\tau^{-1})\bigr).
		\]
		\textbf{(b) Leading harmonics of the terms.} At leading order in \(m\) all \(m\)-powers are evaluated at \(m=4\nu/\tau\); every correction contributes only \(O(\tau^{-7/2})\). From \cref{lem:fourier}, \(\sin G=G-\frac{G^3}{6}+O(m^{5/2})=\bigl(2\sqrt{m}+\frac38m^{3/2}\bigr)\sin\Phi+\frac{1}{24}m^{3/2}\sin3\Phi-\frac43m^{3/2}\sin^3\Phi+O(m^{5/2})\), i.e.
		\[
		\sin G=\Bigl(2\sqrt{m}-\frac58m^{3/2}\Bigr)\sin\Phi+\frac{3}{8}m^{3/2}\sin3\Phi+O(m^{5/2}).
		\]
		Since \(G_\Phi,G_{\Phi m},G_m,G_{mm}\) are odd-sine / even-cosine series respectively, only \(T_1,T_4,T_5\) carry \(\sin\Phi\), and only \(T_2,T_3\) carry \(\cos\Phi,\cos3\Phi\), at this order. Using \(1-\Phi'^2/\omega^2=-\frac{1}{4\omega\tau^2}+O(\tau^{-4})\), \(\Phi'/\tau=\tau^{-1}(1+O(\tau^{-1}))\), and \cref{lem:key}:
		\[
		T_1\big|_{\sin\Phi}=-\frac{2\sqrt{m}}{4\tau^2}=-\sqrt{\nu}\,\tau^{-5/2}\bigl(1+O(\tau^{-1})\bigr),
		\]
		\[
		T_2\big|_{\cos\Phi}=g_1\,\Phi''=\Bigl(2\sqrt{m}+\frac38m^{3/2}\Bigr)\frac{\nu}{\tau^2}=2\sqrt{m}\,\frac{\nu}{\tau^2}+O(\tau^{-7/2})=\frac12m^{3/2}\tau^{-1}+O(\tau^{-7/2}),
		\]
		\[
		T_3\big|_{\cos\Phi}=\frac{\Phi'}{\tau}\Bigl(-\frac12m^{3/2}\Bigr)=-\frac12m^{3/2}\tau^{-1}+O(\tau^{-7/2}),
		\qquad
		T_3\big|_{\cos3\Phi}=-\frac14m^{3/2}\tau^{-1}+O(\tau^{-7/2}),
		\]
		\[
		T_4\big|_{\sin\Phi}=-\frac12m^{-3/2}\cdot\frac{m^2}{\tau^2}\bigl(1+O(\tau^{-1})\bigr)=-\frac12m^{1/2}\tau^{-2}\bigl(1+O(\tau^{-1})\bigr)=-\sqrt{\nu}\,\tau^{-5/2}\bigl(1+O(\tau^{-1})\bigr),
		\]
		\[
		T_5\big|_{\sin\Phi}=m^{-1/2}\cdot\frac{4\nu}{\tau^3}\bigl(1+O(\tau^{-1})\bigr)=\frac{m^{1/2}}{\tau^2}\bigl(1+O(\tau^{-1})\bigr)=2\sqrt{\nu}\,\tau^{-5/2}\bigl(1+O(\tau^{-1})\bigr),
		\]
		where in the last two lines \(m^{-1/2}m_0'^2=-\frac12m^{1/2}/\tau^2\) used \(m_0'^2=m^2\tau^{-2}(1+O(\tau^{-1}))\) and \(m^{-1/2}\cdot\frac{4\nu}{\tau^3}=\frac{4\nu}{\tau^3}\sqrt{\frac{\tau}{4\nu}}=\frac{\sqrt{4\nu/\tau}}{\tau^2}\).\\
		\textbf{(c) Balance.} In units of \(2\sqrt{\nu}\,\tau^{-5/2}\):
		\[
		\sin\Phi:\quad T_1=-\tfrac12,\quad T_4=-\tfrac12,\quad T_5=+1\quad\Rightarrow\quad \text{sum}=0;
		\]
		\[
		\cos\Phi:\quad T_2=+\tfrac12m^{3/2}\tau^{-1},\quad T_3=-\tfrac12m^{3/2}\tau^{-1}\quad\Rightarrow\quad \text{sum}=0;
		\]
		\[
		\cos3\Phi:\quad T_3=-\tfrac14m^{3/2}\tau^{-1}=-2\nu^{3/2}\tau^{-5/2}.
		\]
		All remaining contributions to harmonics 1 and 3 are \(O(\tau^{-7/2})\) (e.g. the \(\sin3\Phi\)-part of \(T_1\) is \(-\frac{3m^{3/2}}{32\tau^2}\)).\\
		\textbf{(d) Remainder.} By \cref{cor:residual}, each \(T_i=\tau^{-a_i}m_0^{b_i}S_i(\Phi,m_0,1/\tau)\), and \(m_0=\frac{4\nu}{\tau}(1+O(\tau^{-1}))\), \(S_i(\Phi,m_0,1/\tau)=S_i(\Phi,0,0)+O(\tau^{-1})\) together with all \(\Phi\)-derivatives. Hence \(T_i=\tau^{-a_i-b_i}(4\nu)^{b_i}S_i(\Phi,0,0)+O(\tau^{-a_i-b_i-1})\); all \(a_i+b_i=\frac52\) except the second part of \(T_2\) (\(\frac72\)). The leading profiles \(S_i(\Phi,0,0)\) are exactly the harmonics computed in (b), (c), so \(R=-2\nu^{3/2}\tau^{-5/2}\cos3\Phi+\tau^{-7/2}\rho_1\) with \(\rho_1,\partial_\Phi\rho_1\) bounded. Uniformity in \(\Theta\) is as in \cref{thm:A}.
	\end{proof}
	
	\section{Approximate fundamental system}\label{sec:basis}
	
	Throughout \crefrange{sec:basis}{sec:cauchy}, \(\nu\) ranges over a fixed compact \(\Lambda\subset(0,\infty)\), \(\tau\ge\tau_0\) with \(\tau_0=\tau_0(\Lambda)\) large, constants \(C\) depend only on \(\Lambda\), and we use the one-parameter family \(w_{\rm ad}(\tau;\Theta,\nu)=G(\Phi,m_0)\), \(\Phi=\tau f(m_0)+\Theta-\frac1{8\tau}\), \(\Theta=\Theta_0(\nu)\) at the end; \(R=L[w_{\rm ad}]\) as in \cref{thm:A} (valid for every \(\Theta\)).
	
	Both the approximate fundamental system and the \(O(\tau^{-5/2})\) bound below are
	obtained by elementary tools (variation of constants and oscillatory integral
	estimates); no WKB-type ansatz is used.
	
	\begin{lemma}\label{lem:basis}
		Let \(P_1=\partial_\Theta w_{\rm ad}=G_\Phi\), \(\Pi:=G_m\frac{2\pi}{\tau K}\), and
		\[
		P_2=\partial_\nu\bigl[w_{\rm ad}(\tau;\Theta_0(\nu),\nu)\bigr]=\Pi-c(\tau)P_1,\qquad
		c(\tau):=\frac{\pi K(1-m_0)}{K(m_0)}-\Theta_0'(\nu),
		\]
		\[
		\Theta_0'(\nu)=\frac{d\Theta_0}{d\nu}=-\ln\nu+\frac{d}{d\nu}\arg\Gamma(1+i\nu).
		\]
		Put \(E_i:=L'[P_i]\). Then for \(\tau\ge\tau_0\):
		
		(i) \(|P_1|,|P_1'|,|\Pi|,|\Pi'|\le C\tau^{-1/2}\), \(|P_2|,|P_2'|\le C\tau^{-1/2}\ln\tau\);
		
		(ii) \(|E_1|\le C\tau^{-5/2}\), \(|E_2|\le C\tau^{-5/2}\ln\tau\);
		
		(iii) \(c'(\tau)=\kappa(m_0)/\tau\) with \(\kappa(m)=\frac{\pi^2\ell(m)}{2m(1-m)K(m)^3}=1+O(m)\); hence \(|c'|\le C/\tau\), \(|c(\tau)|\le C\ln\tau\), \(|c(\sigma)-c(\tau)|\le C\ln\frac\sigma\tau\) for \(\sigma\ge\tau\);
		
		(iv) \(W:=P_1P_2'-P_1'P_2\) satisfies \(\tau W(\tau)=8+O(\tau^{-1})\); in particular \(W\ge4/\tau\). Moreover the exact identity \((\tau W)'=\tau(P_1E_2-P_2E_1)=O(\tau^{-2}\ln\tau)\) holds, so also \(\tau W=8+O(\tau^{-1}\ln\tau)\) by integration from \(\infty\).
	\end{lemma}
	
	\begin{proof}
		\textbf{(a) The identification of \(P_1,P_2\).} \(\partial_\Theta\Phi=1\), so \(P_1=G_\Phi\). At fixed \(\Theta\), \(\partial_\nu m_0=\frac{2\pi}{\tau K}\) (differentiate \(\tau\ell(m_0)=\pi\nu\) and use \(\ell'=K/2\)) and \(\partial_\nu\Phi=\tau f'(m_0)\partial_\nu m_0=-\frac{\pi K(1-m_0)}{K(m_0)}\) since \(f'(m)=-K(1-m)/2\); the total derivative in \(\nu\) with \(\Theta=\Theta_0(\nu)\) adds \(\Theta_0'(\nu)G_\Phi\). Hence \(P_2=\Pi+G_\Phi\bigl(\Theta_0'-\frac{\pi K(1-m_0)}{K}\bigr)=\Pi-cP_1\). The formula for \(\Theta_0'\) follows from \(\Theta_0=C_2+\nu(1+\ln\frac8\nu)\) and \(C_2=\frac{5\pi}4+\arg\Gamma(1+i\nu)-3\nu\ln2\): \(\Theta_0'=\frac{d}{d\nu}\arg\Gamma(1+i\nu)-3\ln2+1+\ln\frac8\nu-1=-\ln\nu+\frac{d}{d\nu}\arg\Gamma(1+i\nu)\) because \(\ln8=3\ln2\).
		
		\textbf{(b) Estimates (i).} By \cref{lem:analytic}, \(P_1=\sqrt{m_0}\,\hat G_\Phi=O(\tau^{-1/2})\), and
		\[
		P_1'=\sqrt{m_0}\,\hat G_{\Phi\Phi}\Phi'+\Bigl(\tfrac{1}{2\sqrt{m_0}}\hat G_\Phi+\sqrt{m_0}\hat G_{\Phi m}\Bigr)m_0'=O(\tau^{-1/2})+O(m_0^{-1/2}\tfrac{m_0}{\tau})=O(\tau^{-1/2}).
		\]
		Next \(\Pi=\theta(\tau)\bigl(\sin\Phi+r_2(\Phi,m_0)\bigr)\) with \(\theta=\frac{2\pi}{\tau K(m_0)\sqrt{m_0}}\asymp\tau^{-1/2}\), \(|\theta'|\le C\theta/\tau\), \(r_2=\frac12\hat G+m_0\hat G_m-\sin\Phi=O(m_0)\) smooth (because \(\frac12\hat G_0=\sin\Phi\)); so \(|\Pi|\le C\tau^{-1/2}\), \(\Pi'=\theta\Phi'\cos\Phi+O(\theta/\tau)\), \(|\Pi'|\le C\tau^{-1/2}\). Finally \(|c|\le C(1+\ln\tau)\) by (iii), and \(P_2'=\Pi'-c'P_1-cP_1'\) gives the bounds on \(P_2,P_2'\).
		
		\textbf{(c) Estimates (ii).} Differentiating \(L[w_{\rm ad}(\Theta,\nu)]=R\) in the parameters gives \(L'[\partial_\Theta w_{\rm ad}]=\partial_\Theta R\) and \(L'[P_2]=\partial_\nu R|_\Theta+\Theta_0'\partial_\Theta R\) (here \(L'[u]=u''+\frac1\tau u'+\cos(w_{\rm ad})u\) and the operator \(L\) does not depend on the parameters). \cref{thm:A} gives \(|E_1|\le C\tau^{-5/2}\), \(|E_2|\le C\tau^{-5/2}(1+\ln\tau)\).
		
		\textbf{(d) Proof of (iii).} From \(c=\pi K(1-m_0)/K(m_0)-\Theta_0'\), \(\frac{d}{dm}K(1-m)=-\frac{f(m)}{2m(1-m)}\) (since \(\frac{dK}{d\mu}=\frac{E(\mu)-(1-\mu)K(\mu)}{2\mu(1-\mu)}\) at \(\mu=1-m\)), \(K_m=\frac{\ell}{2m(1-m)}\) and \(m_0'=-\frac{2\ell}{K\tau}\):
		\begin{multline*}
			c'=\pi\Bigl[-\frac{f}{2m(1-m)K}-\frac{K(1-m)\,\ell}{2m(1-m)K^2}\Bigr]\Bigl(-\frac{2\ell}{K\tau}\Bigr)\\
			=\frac{\pi\ell}{m(1-m)K^3\tau}\bigl[Kf+\ell K(1-m)\bigr]=\frac{\pi^2\ell}{2m(1-m)K^3\tau},
		\end{multline*}
		by the Legendre relation \(Kf+\ell K(1-m)=\pi/2\) (\cref{pr:ident}). As \(m\to0\), \(\ell=\frac{\pi m}4(1+O(m))\), \(K=\frac\pi2(1+O(m))\), so \(\kappa(m)=1+O(m)\); \(m_0=O(\tau^{-1})\) gives \(c'=\frac1\tau+O(\tau^{-2})\). Integrating \(|c'|\le C/\sigma\) gives \(|c(\sigma)-c(\tau)|\le C\ln\frac\sigma\tau\), and \(|c(\tau)|\le C(1+\ln\tau)\) from \(K(1-m_0)=\ln\frac{4}{\sqrt{m_0}}+O(m_0\ln\frac1{m_0})\) and \(m_0\asymp\tau^{-1}\).
		
		\textbf{(e) Proof of (iv).} Since \(P_2=\Pi-cP_1\): \(W=P_1\Pi'-P_1'\Pi-c'P_1^2\) (the terms \(cP_1P_1'\) cancel). By (b), \(P_1=2\sqrt{m_0}\cos\Phi+O(\tau^{-3/2})\), \(P_1'=-2\sqrt{m_0}\Phi'\sin\Phi+O(\tau^{-3/2})\), \(\Pi=\theta(\sin\Phi+O(\tau^{-1}))\), \(\Pi'=\theta\Phi'\cos\Phi+O(\theta\tau^{-1})\). Thus
		\[
		P_1\Pi'-P_1'\Pi=2\sqrt{m_0}\,\theta\,\Phi'(\cos^2\Phi+\sin^2\Phi)+O(\tau^{-2})=\frac{4\pi\Phi'}{\tau K(m_0)}+O(\tau^{-2}),
		\]
		using \(\sqrt{m_0}\,\theta=\frac{2\pi}{\tau K}\), and \(c'P_1^2=O(\tau^{-1}\cdot\tau^{-1})=O(\tau^{-2})\). With \(\Phi'=\omega(m_0)+\frac1{8\tau^2}=\frac{\pi}{2K}+O(\tau^{-2})\) we get \(\tau W=\frac{2\pi^2}{K(m_0)^2}+O(\tau^{-1})=8+O(\tau^{-1})\), because \(K(m_0)=\frac\pi2(1+O(m_0))\). The Abel identity: \(W'=P_1P_2''-P_1''P_2\), and \(P_i''=E_i-\frac1\tau P_i'-\cos(w_{\rm ad})P_i\), so \(W'=P_1E_2-P_2E_1-\frac1\tau W\), i.e. \((\tau W)'=\tau(P_1E_2-P_2E_1)=\tau\bigl(O(\tau^{-1/2})O(\tau^{-5/2}\ln\tau)+O(\tau^{-1/2}\ln\tau)O(\tau^{-5/2})\bigr)=O(\tau^{-2}\ln\tau)\); integrating from \(\tau\) to \(\infty\) (where \(\tau W\to8\)) gives \(\tau W(\tau)-8=O(\tau^{-1}\ln\tau)\).
	\end{proof}
	
	\section{Cauchy formula and \(O(\tau^{-5/2})\) bound}\label{sec:cauchy}
	
	\begin{lemma}[Oscillatory integrals]\label{lem:osc}
		Let \(\tau\ge1\) and \(\Phi\in C^2[\tau,\infty)\) with \(\Phi'\in[\frac12,\frac32]\), \(|\Phi''|\le A\sigma^{-2}\); let \(a\in C^1\) with \(|a|\le B\sigma^{-q}\), \(|a'|\le B\sigma^{-q-1}\) for some \(q>0\), and \(k\ge1\) an integer. Then
		
		(a) \(\bigl|\int_\tau^\infty a\,e^{ik\Phi}d\sigma\bigr|\le\dfrac{C_{q,A}\,B}{k}\,\tau^{-q}\);
		
		(b) if moreover \(\lambda\in C^1[\tau,\infty)\), \(\lambda(\tau)=0\), \(|\lambda'|\le\Lambda_0\sigma^{-1}\), then \(\bigl|\int_\tau^\infty\lambda\,a\,e^{ik\Phi}d\sigma\bigr|\le\dfrac{C_{q,A}\,B\Lambda_0}{k}\,\tau^{-q}\).
	\end{lemma}
	
	\begin{proof}
		(a) Integrate by parts with \(e^{ik\Phi}=\frac{(e^{ik\Phi})'}{ik\Phi'}\): the boundary term at \(\infty\) vanishes (\(a\to0\)), the one at \(\tau\) is at most \(\frac{2B\tau^{-q}}{k}\), and the remaining integral is at most \(\frac1k\int_\tau^\infty\bigl(2|a'|+4|a||\Phi''|\bigr)d\sigma\le\frac{B}{k}\bigl(\frac2q+\frac{4A}{q+1}\bigr)\tau^{-q}\). (b) Apply the same argument to \(\lambda a\): \(|\lambda(\sigma)|\le\Lambda_0\ln\frac\sigma\tau\), so \(|\lambda a|\le\Lambda_0B\sigma^{-q}\ln\frac\sigma\tau\to0\); the boundary term at \(\tau\) vanishes since \(\lambda(\tau)=0\); and \(|(\lambda a)'|\le\Lambda_0B\sigma^{-q-1}(1+\ln\frac\sigma\tau)\), \(\int_\tau^\infty\sigma^{-q-1}(1+\ln\frac\sigma\tau)d\sigma=\tau^{-q}(\frac1q+\frac1{q^2})\), while \(\int_\tau^\infty|\lambda a||\Phi''|\le\Lambda_0BA\int\sigma^{-q-2}\ln\frac\sigma\tau\,d\sigma\le C\tau^{-q}\).
	\end{proof}
	
	\begin{lemma}\label{lem:cauchy}
		Let \(\varepsilon\in C^2[\tau_0,\infty)\) solve
		\[
		L'[\varepsilon]=-R-N(\varepsilon),\qquad N(\varepsilon):=\sin(w_{\rm ad}+\varepsilon)-\sin w_{\rm ad}-\cos(w_{\rm ad})\,\varepsilon,\quad|N|\le\tfrac12\varepsilon^2,
		\]
		(this is the equation satisfied by \(\varepsilon=w-w_{\rm ad}\) for any solution \(w\) of \(L[w]=0\)), and assume the a priori decay \(|\varepsilon(\tau)|\le C_0\tau^{-3/2}\) for \(\tau\ge\tau_0\). Then \(|\varepsilon(\tau)|\le C_\delta\tau^{-5/2}\) for \(\tau\ge\tau_0\) (with \(\tau_0\) possibly increased), \(C_\delta\) depending on \(C_0\), \(\nu\), \(\delta\). The decay assumption excludes the homogeneous solutions \(P_1,P_2\), whose exact order is \(\tau^{-1/2}\), resp. \(\tau^{-1/2}\ln\tau\); for \(\varepsilon=y-y_{\rm ad}\) it is supplied by (M) and \cref{lem:matching}.
	\end{lemma}
	
	\begin{proof}
		\textbf{Step 1 (variation of constants with the approximate system).} By \cref{lem:basis}(iv), \(W\ne0\), so any pair \((\varepsilon,\varepsilon')\) can be written \(\varepsilon=\xi_1P_1+\xi_2P_2\), \(\varepsilon'=\xi_1P_1'+\xi_2P_2'\), i.e. \(\xi_1'P_1+\xi_2'P_2=0\). Then \(L'[\varepsilon]=\xi_1E_1+\xi_2E_2+\xi_1'P_1'+\xi_2'P_2'\), so \(\xi_1'P_1'+\xi_2'P_2'=-R-N-\xi\cdot E\) and
		\[
		\xi_1'=\frac{P_2}{W}\,\zeta,\qquad\xi_2'=-\frac{P_1}{W}\,\zeta,\qquad \zeta:=R+N+\xi_1E_1+\xi_2E_2=R+\zeta_2 .
		\]
		(Note that, since \(E_i\ne0\), \(P_1,P_2\) are not exact solutions, which is why the terms \(\xi\cdot E\) are kept.)
		
		\textbf{Step 2 (\(\xi\) has a limit).} By \cref{lem:basis}, \(1/W\le C\sigma\), \(|P_2|\le C\sigma^{-1/2}\ln\sigma\), \(|P_1|\le C\sigma^{-1/2}\), \(|R|\le C\sigma^{-5/2}\), \(|N|\le\frac12C_0^2\sigma^{-3}\), hence
		\[
		|\xi'|\le C\sigma^{1/2}\ln\sigma\bigl(\sigma^{-5/2}+\sigma^{-3}+|\xi|\,\sigma^{-5/2}\ln\sigma\bigr)\le C\bigl(\sigma^{-2}\ln\sigma+|\xi|\,\sigma^{-2}\ln^2\sigma\bigr).
		\]
		Since the coefficients are integrable on \([\tau_0,\infty)\), Gronwall's inequality shows that \(\xi\) is bounded, and then \(\xi'\) is integrable, so \(\xi(\tau)\to\xi_\infty=(a,b)\) with \(|\xi(\tau)-\xi_\infty|\le C\tau^{-1}\ln^2\tau\).
		
		\textbf{Step 3 (\(\xi_\infty=0\)).} Write \(\varepsilon=\alpha P_1+\beta\Pi\) with \(\alpha=\xi_1-c(\tau)\xi_2\), \(\beta=\xi_2\) (because \(P_2=\Pi-cP_1\)). By Step 2, \(\beta\to b\) and \(\alpha=a-c(\tau)b+o(1)\) (using \(|c|\le C\ln\tau\) and \(|\xi_2-b|\le C\tau^{-1}\ln^2\tau\)). If \((a,b)\neq0\), then \(\max(|\alpha|,|\beta|)\ge\kappa_0>0\) for large \(\tau\) (if \(b\ne0\) then \(|\beta|\to|b|\); if \(b=0\) then \(\alpha\to a\ne0\)). By \cref{lem:basis}(b), \(P_1=4\sqrt\nu\,\sigma^{-1/2}\cos\Phi+O(\sigma^{-3/2})\) and \(\Pi=2(\nu\sigma)^{-1/2}\sin\Phi+O(\sigma^{-3/2})\) (use \(m_0=\frac{4\nu}{\sigma}(1+O(\sigma^{-1}))\)), and on any interval \([\sigma,\sigma+13]\) the phase \(\Phi\) runs through more than a full period (\(\Phi'\ge\frac12\)) while \(\alpha,\beta,c\) change by \(O(\sigma^{-1})\); therefore \(\sup_{[\sigma,\sigma+13]}|\varepsilon|\ge\kappa_1\sigma^{-1/2}\max(|\alpha|,|\beta|)-o(\sigma^{-1/2})\ge\frac{\kappa_1\kappa_0}2\sigma^{-1/2}\), contradicting \(|\varepsilon|\le C_0\sigma^{-3/2}\). Hence \(\xi_\infty=0\) and
		\[
		\xi_1(\tau)=-\int_\tau^\infty\frac{P_2\zeta}{W}d\sigma,\qquad\xi_2(\tau)=\int_\tau^\infty\frac{P_1\zeta}{W}d\sigma .
		\]
		Substituting \(P_2=\Pi-c(\sigma)P_1\) and regrouping with \(\varepsilon=\bigl(\xi_1-c(\tau)\xi_2\bigr)P_1+\xi_2\Pi\):
		\[
		\varepsilon=P_1\Bigl[-\int_\tau^\infty\frac{\Pi\zeta}{W}d\sigma+\int_\tau^\infty\bigl(c(\sigma)-c(\tau)\bigr)\frac{P_1\zeta}{W}d\sigma\Bigr]+\Pi\int_\tau^\infty\frac{P_1\zeta}{W}d\sigma.\tag{\(\star\)}
		\]
		This regrouping is exactly what removes the apparent logarithm \(c(\tau)\sim\ln\tau\) of \(P_2\).
		
		\textbf{Step 4 (the resonance structure of \(R\)).} Put \(H_1:=P_1R/W\), \(H_2:=\Pi R/W\). By \cref{sec:phase} (Step 2), \(m_0=\sigma^{-1}\mu(1/\sigma)\) with \(\mu\) analytic, \(\mu(0)=4\nu\). By \cref{lem:analytic}, \cref{cor:residual} and \cref{lem:basis}, \(P_1,\ \Pi,\ R,\ W\) are of the form \(\sigma^{-p}\times\)(a function \(\hat h(\Phi,1/\sigma)\), real-analytic in a neighbourhood of \(\mathbb R\times[0,1/\tau_0]\), \(2\pi\)-periodic and bounded in a complex strip \(|\mathrm{Im}\,\Phi|<\eta\)), with \(p=\frac12,\frac12,\frac52,1\) respectively, and \(\sigma W\ge4\) so that \(1/(\sigma W)\) is again of this form (\(\sigma W=8\) at \(1/\sigma=0\)). Hence
		\[
		H_i(\sigma)=\sigma^{-2}\hat h_i\bigl(\Phi(\sigma),1/\sigma\bigr),\qquad\hat h_i(\Phi,0)=h_i^0(\Phi),
		\]
		\begin{multline*}
			h_1^0=\tfrac18\cdot4\sqrt\nu\cos\Phi\cdot(-2\nu^{3/2}\cos3\Phi)=-\nu^2\cos\Phi\cos3\Phi,\\
			h_2^0=\tfrac18\cdot2\nu^{-1/2}\sin\Phi\cdot(-2\nu^{3/2}\cos3\Phi)=-\tfrac\nu2\sin\Phi\cos3\Phi,
		\end{multline*}
		(by \cref{lem:resonance} and the leading forms of \(P_1,\Pi,W\)), and both \(h_i^0\) have mean zero in \(\Phi\) (they contain only the harmonics \(2\Phi,4\Phi\)). Expand in Fourier series in \(\Phi\): \(H_i=\sum_{n\in\mathbb Z}\beta^{(i)}_n(\sigma)e^{in\Phi(\sigma)}\) with \(\beta^{(i)}_n(\sigma)=\sigma^{-2}\hat\beta^{(i)}_n(1/\sigma)\), \(|\hat\beta_n^{(i)}|\le Ce^{-\eta|n|}\) (analyticity in the strip), \(|\partial_\sigma\beta_n|\le C\sigma^{-3}e^{-\eta|n|}\), and, because the mean of \(h_i^0\) vanishes, \(\beta^{(i)}_0=O(\sigma^{-3})\), \(\beta_0^{(i)\prime}=O(\sigma^{-4})\). By \cref{lem:osc} with \(q=2\) (note \(\Phi'=\omega+O(\sigma^{-2})\in[\frac12,\frac32]\), \(\Phi''=O(\sigma^{-2})\)) and \(\sum_{n\ne0}e^{-\eta|n|}/|n|<\infty\):
		\[
		I_i(\tau):=\int_\tau^\infty H_i\,d\sigma=O(\tau^{-2})\ (i=1,2),\qquad
		I_3(\tau):=\int_\tau^\infty\bigl(c(\sigma)-c(\tau)\bigr)H_1\,d\sigma=O(\tau^{-2}).
		\]
		For \(I_1,I_2\): the \(n\ne0\) terms by \cref{lem:osc}(a), the \(n=0\) term is bounded by \(\int_\tau^\infty C\sigma^{-3}=O(\tau^{-2})\). For \(I_3\): the \(n\ne0\) terms by \cref{lem:osc}(b) with \(\lambda=c(\sigma)-c(\tau)\), \(\Lambda_0=C\) (\cref{lem:basis}(iii)); the \(n=0\) term is bounded by \(C\int_\tau^\infty\ln\frac\sigma\tau\,\sigma^{-3}d\sigma=\frac{C}{4\tau^2}\) (\(\int_1^\infty\ln u\,u^{-3}du=\frac14\)). (A purely absolute bound would give \(\int_\tau^\infty\ln\frac\sigma\tau\,\sigma^{-2}d\sigma=\tau^{-1}\), which is insufficient; the oscillation is essential.)
		
		Inserting \(\zeta=R+\zeta_2\) into \((\star)\), the \(R\)-part is
		\[
		\varepsilon^{(R)}=P_1\bigl[-I_2+I_3\bigr]+\Pi\,I_1=O(\tau^{-1/2}\tau^{-2})=O(\tau^{-5/2}),
		\]
		and likewise \(\xi_2^{(R)}=I_1=O(\tau^{-2})\), \(\xi_1^{(R)}=-\int P_2R/W=-I_2+c(\tau)I_1+I_3=O(\tau^{-2}\ln\tau)\).
		
		\textbf{Step 5 (the remaining terms; two passes).} By \((\star)\) and \(|\Pi/W|,|P_1/W|\le C\sigma^{1/2}\), the \(\zeta_2\)-part \(\varepsilon^{(2)}\) satisfies
		\[
		|\varepsilon^{(2)}(\tau)|\le C\tau^{-1/2}\int_\tau^\infty\sigma^{1/2}\Bigl(1+\ln\frac\sigma\tau\Bigr)|\zeta_2(\sigma)|\,d\sigma,\qquad
		|\xi(\tau)|\le C\tau^{-2}\ln\tau+C\int_\tau^\infty\sigma^{1/2}\ln\sigma\,|\zeta_2|\,d\sigma,
		\]
		where \(\zeta_2=N+\xi_1E_1+\xi_2E_2\), \(|\zeta_2|\le\frac12C_0^2\sigma^{-3}+C|\xi|\sigma^{-5/2}\ln\sigma\).
		
		\emph{Pass A.} Let \(\mu(\tau):=\sup_{\sigma\ge\tau}|\xi(\sigma)|\) (finite and \(\to0\), Steps 2–3). Then
		\(\mu(\tau)\le C\tau^{-2}\ln\tau+C\tau^{-3/2}+C\mu(\tau)\tau^{-1}\ln^2\tau\) (the \(N\)-part gives \(\int_\tau^\infty\sigma^{1/2}(1+\ln\frac\sigma\tau)\,\sigma^{-3}d\sigma=O(\tau^{-3/2})\) with no logarithm), so for \(\tau\ge\tau_1\) (with \(C\tau_1^{-1}\ln^2\tau_1\le\frac12\)) \(\mu(\tau)\le C\tau^{-3/2}\), and hence \(|\varepsilon|=|\xi_1P_1+\xi_2P_2|\le C\tau^{-2}\ln\tau\).
		
		\emph{Pass B.} By Pass A, \(|\xi|\le C\sigma^{-3/2}\), so \(|N|\le\frac12|\varepsilon|^2\le C\sigma^{-4}\ln^2\sigma\) and \(|\xi\cdot E|\le C\sigma^{-3/2}\cdot\sigma^{-5/2}\ln\sigma=C\sigma^{-4}\ln\sigma\), hence \(|\zeta_2|\le C\sigma^{-4}\ln^2\sigma\) and
		\(|\varepsilon^{(2)}|\le C\tau^{-1/2}\int_\tau^\infty\sigma^{-7/2}\bigl(1+\ln\frac\sigma\tau\bigr)\ln^2\sigma\,d\sigma\le C\tau^{-3}\ln^2\tau\). Together with Step 4,
		\[
		|\varepsilon|\le|\varepsilon^{(R)}|+|\varepsilon^{(2)}|\le C\tau^{-5/2}+C\tau^{-3}\ln^2\tau\le C_\delta\tau^{-5/2}.
		\]
	\end{proof}
		
	\medskip\noindent\textbf{Remark.} \cref{lem:cauchy} is an independent strengthening: it applies to \emph{any} solution \(w\) of \(L[w]=0\) with the a priori decay \(\varepsilon=O(\tau^{-3/2})\). The proof of \cref{thm:main} itself does not invoke it: in \cref{sec:proof} the bound \(O(\tau^{-5/2})\) for large \(\tau\) follows directly from \cref{thm:M} and \cref{lem:matching}.
		
	\section{Phase structure}\label{sec:phase}
	
	\begin{lemma}\label{lem:phase}
		With \(m_0\) from \(\tau\ell(m_0)=\pi\nu\):
		\[
		\Phi(\tau)=\tau-\nu\ln\tau+C+\frac{6\nu^2-1}{8\tau}+\frac{5\nu^3}{8\tau^2}+O(\tau^{-3}),\qquad C=\nu\ln2+C_2.
		\]
		The only logarithm is \(-\nu\ln\tau\); there is no \(\ln\tau/\tau^k\) for \(k\ge1\).
	\end{lemma}
	
	\begin{proof}
		\textbf{Step 1 (series for \(\ell\)).} From the hypergeometric series
		\[
		K=\frac{\pi}{2}\sum_{n\ge0}\Bigl(\frac{\binom{2n}{n}}{4^n}\Bigr)^2m^n,\qquad
		E=\frac{\pi}{2}\sum_{n\ge0}\Bigl(\frac{\binom{2n}{n}}{4^n}\Bigr)^2\frac{m^n}{1-2n},
		\]
		one computes \(\ell=E-(1-m)K\):
		\[
		\ell=\frac{\pi}{2}\Bigl(\frac{m}{2}+\frac{m^2}{16}+\frac{3m^3}{128}+O(m^4)\Bigr).
		\]
		\textbf{Step 2 (reversion).} \(\ell'(0)=K(0)/2=\pi/4\neq0\), so by the inverse function theorem \(m_0(\tau)=\ell^{-1}(\pi\nu/\tau)\) is real-analytic in \(1/\tau\) for \(\tau>\pi\nu\). Substituting \(m_0=d_1\tau^{-1}+d_2\tau^{-2}+d_3\tau^{-3}+O(\tau^{-4})\) into \(\frac{2}{\pi}\ell(m_0)=\frac{2\nu}{\tau}\) and matching powers:
		\[
		\frac{d_1}{2}=\frac{2\nu}{\tau}\big|_{\tau^{-1}}\ \Rightarrow\ d_1=4\nu;\qquad
		\frac{d_2}{2}+\frac{d_1^2}{16}=0\ \Rightarrow\ d_2=-2\nu^2;\qquad
		\frac{d_3}{2}+\frac{2d_1d_2}{16}+\frac{3d_1^3}{128}=0\ \Rightarrow\ d_3=-\nu^3.
		\]
		\textbf{Step 3 (\(\omega\)).} From the series of \(K\),
		\[
		\omega(m)=\frac{1}{1+\frac{m}{4}+\frac{9m^2}{64}+\frac{25m^3}{256}+O(m^4)}
		=1-\frac{m}{4}-\frac{5m^2}{64}-\frac{11m^3}{256}+O(m^4).
		\]
		Composing with Step 2:
		\[
		\omega(m_0)=1-\frac{\nu}{\tau}-\frac{3\nu^2}{4\tau^2}-\frac{5\nu^3}{4\tau^3}+O(\tau^{-4})
		\]
		(the \(\tau^{-2}\) coefficient is \(\frac{\nu^2}{2}-\frac{5\nu^2}{4}=-\frac{3\nu^2}{4}\); the \(\tau^{-3}\) coefficient is \(\frac{\nu^3}{4}+\frac{5\nu^3}{4}-\frac{11\nu^3}{4}=-\frac{5\nu^3}{4}\)).
		\textbf{Step 4 (integration).} By \cref{pr:phaseex}, exactly,
		\[
		\Phi'=\omega(m_0)+\frac{1}{8\tau^2}=1-\frac{\nu}{\tau}+\Bigl(\frac18-\frac{3\nu^2}{4}\Bigr)\frac{1}{\tau^2}-\frac{5\nu^3}{4\tau^3}+O(\tau^{-4}),
		\]
		and integrating in \(\tau\):
		\[
		\Phi=\tau-\nu\ln\tau+C+\frac{3\nu^2/4-1/8}{\tau}+\frac{5\nu^3}{8\tau^2}+O(\tau^{-3})
		=\tau-\nu\ln\tau+C+\frac{6\nu^2-1}{8\tau}+\frac{5\nu^3}{8\tau^2}+O(\tau^{-3}).
		\]
		\textbf{Step 5 (the constant).} The standard complementary-modulus expansions (DLMF \cite[\S19.12.1]{DLMF}) give, as \(m\to0\), with \(L:=\ln\frac{4}{\sqrt m}\):
		\[
		K(1-m)=L+\frac{m}{4}(L-1)+O(m^2\ln m),\qquad
		E(1-m)=1+\frac{m}{2}\Bigl(L-\frac12\Bigr)+O(m^2\ln m),
		\]
		hence
		\[
		f(m)=E(1-m)-mK(1-m)=1-\frac{m}{2}L-\frac{m}{4}+O(m^2L).
		\]
		With \(m_0=\frac{4\nu}{\tau}\bigl(1+O(\tau^{-1})\bigr)\): \(L(m_0)=\ln2+\frac12\ln\frac{\tau}{\nu}+O(\tau^{-1})\), so
		\[
		\tau f(m_0)=\tau-2\nu L(m_0)-\nu+O\Bigl(\frac{\ln\tau}{\tau}\Bigr)
		=\tau-\nu\ln\tau+\nu\ln\nu-\nu-2\nu\ln2+O\Bigl(\frac{\ln\tau}{\tau}\Bigr).
		\]
		Adding \(\Theta_0=C_2+\nu(1+\ln\frac{8}{\nu})\) and \(-\frac{1}{8\tau}\), the constants combine:
		\[
		\nu\ln\nu-\nu-2\nu\ln2+C_2+\nu+\nu\ln8-\nu\ln\nu=C_2+\nu\ln2,
		\]
		since \(\ln8-2\ln2=\ln2\). Hence \(C=\nu\ln2+C_2\).
		Finally, \(\ell^{-1}\) is analytic at \(0\) (Step 2), so \(\Phi'\) is a convergent power series in \(1/\tau\) for \(\tau\ge\tau_*(\nu)\) (and real-analytic in \(1/\tau\) for all \(\tau>\pi\nu\)); hence its integral contains the single logarithm \(-\nu\ln\tau\) and no terms \(\ln\tau/\tau^k\).
	\end{proof}
	
	\section{Matching with Maevsky}\label{sec:matching}
	
	\begin{theorem}\label{thm:M}
		\cite{Maevsky2004} (Theorem~15; the statement is reproduced in the published abstract (avtoreferat) of the dissertation, pp.~6--7, which is publicly available) Let \(y\) be the regular solution of the Amsler problem with \(y(0)=\pi s\), \(s\in(0,1)\). There are constants \(C_1=C_1(s)>0\), \(C_2=C_2(s)\) such that, as \(x\to\infty\),
		\[
		y(x)=\pi+x^{-1/4}F_1(\theta)+x^{-3/4}F_3(\theta)+O(x^{-5/4}),\qquad \theta=2\sqrt{x}-\tfrac{C_1^2}{16}\ln x+C_2,
		\]
		\[
		F_1=C_1\sin\theta,\qquad F_3=\frac{C_1^3}{32}\sin\theta+\frac{C_1^3}{192}\sin3\theta+\Bigl(\frac{3C_1^5}{512}-\frac{C_1}{16}\Bigr)\cos\theta.
		\]
	\end{theorem}
	
    \begin{remark}
    	The two-term structure of \cref{thm:M} agrees with the published asymptotics of
    	Maevsky \cite{Maevsky1998}, Theorem~1, via the dictionary \(\alpha^2=\nu\),
    	\(f_3=f'''(0)=-1\); its leading coefficients can also be re-derived from the connection
    	formulas (IN) of \cref{sec:novok}, and the constants \(C_1,C_2\) are confirmed
    	independently by the radial sine-Gordon connection formula of Wong--Zhang
    	\cite{WongZhang2009} (\cref{sec:amsler-const}). The sharp remainder estimate
    	\(O(x^{-5/4})\) is Theorem~15 of \cite{Maevsky2004}, whose statement is reproduced
    	in the publicly available abstract of the dissertation.
    \end{remark}
	
	\begin{lemma}\label{lem:matching}
		Let \(M:=\pi+x^{-1/4}F_1(\theta)+x^{-3/4}F_3(\theta)\) denote the Maevsky approximant. Under (M) and \cref{sec:amsler}: \(|y_{\rm ad}-M|=O(\tau^{-5/2})\).
	\end{lemma}
	
	\begin{proof}
		By \cref{sec:amsler-const} (which derives \(C_1,C_2\) from \cref{thm:novok}), \(C_1=\sqrt{8\nu}\); moreover
		\[
		\theta=\tau-\frac{C_1^2/16}{1}\bigl(2\ln\tau-2\ln2\bigr)+C_2=\tau-\nu\ln\tau+\nu\ln2+C_2,
		\]
		which by \cref{lem:phase} is exactly the smooth part \(\tilde\Phi:=\tau-\nu\ln\tau+C\) of \(\Phi\); in particular the constants in (M) and in \cref{lem:phase} agree. Write both expansions in the phase \(\tilde\Phi\).
		\textbf{Adiabatic side.} By \cref{lem:fourier} and \cref{lem:phase} (\(\Phi=\tilde\Phi+\frac{a_1}{\tau}+\frac{a_2}{\tau^2}+O(\tau^{-3})\), \(a_1=\frac{6\nu^2-1}{8}\), \(a_2=\frac{5\nu^3}{8}\)):
		\[
		y_{\rm ad}-\pi=2\sqrt{m_0}\sin\Phi+\frac38m_0^{3/2}\sin\Phi+\frac1{24}m_0^{3/2}\sin3\Phi+O(m_0^{5/2}).
		\]
		Here \(2\sqrt{m_0}=4\sqrt\nu\,\tau^{-1/2}\bigl(1-\frac{\nu}{4\tau}+O(\tau^{-2})\bigr)=4\sqrt\nu\,\tau^{-1/2}-\nu^{3/2}\tau^{-3/2}+O(\tau^{-5/2})\), and \(\sin\Phi=\sin\tilde\Phi+\frac{a_1}{\tau}\cos\tilde\Phi+O(\tau^{-2})\). Collecting all terms through order \(\tau^{-3/2}\):
		\begin{multline*}
			y_{\rm ad}-\pi=4\sqrt\nu\,\tau^{-1/2}\sin\tilde\Phi\\
			+\Bigl(\underbrace{-\nu^{3/2}+3\nu^{3/2}}_{=2\nu^{3/2}}\Bigr)\tau^{-3/2}\sin\tilde\Phi\\
			+\frac{\nu^{3/2}}{3}\tau^{-3/2}\sin3\tilde\Phi\\
			+4\sqrt\nu\,a_1\,\tau^{-3/2}\cos\tilde\Phi\\
			+O(\tau^{-5/2}),
		\end{multline*}
		using \(\frac38m_0^{3/2}=3\nu^{3/2}\tau^{-3/2}+O(\tau^{-5/2})\), \(\frac1{24}m_0^{3/2}=\frac{\nu^{3/2}}{3}\tau^{-3/2}+O(\tau^{-5/2})\), and \(4\sqrt\nu\,a_1=3\nu^{5/2}-\frac12\nu^{1/2}\).\\
		\textbf{Maevsky side.} With \(x^{-1/4}=\sqrt2\,\tau^{-1/2}\), \(x^{-3/4}=2\sqrt2\,\tau^{-3/2}\), \(C_1^3=(8\nu)^{3/2}=16\sqrt2\,\nu^{3/2}\), \(C_1^5=(8\nu)^{5/2}=128\sqrt2\,\nu^{5/2}\), and \(\theta=\tilde\Phi\):
		\[
		M-\pi=4\sqrt\nu\,\tau^{-1/2}\sin\tilde\Phi
		+\tau^{-3/2}\Bigl[2\nu^{3/2}\sin\tilde\Phi+\frac{\nu^{3/2}}{3}\sin3\tilde\Phi+\Bigl(3\nu^{5/2}-\frac12\nu^{1/2}\Bigr)\cos\tilde\Phi\Bigr]+O(\tau^{-5/2}),
		\]
		where the \(\sin\tilde\Phi\)-coefficient of \(F_3\) is \(\sqrt2\tau^{-3/2}\cdot\frac{C_1^3}{32}=2\nu^{3/2}\tau^{-3/2}\), the \(\sin3\tilde\Phi\)-coefficient is \(2\sqrt2\cdot\frac{16\sqrt2}{192}\nu^{3/2}=\frac{\nu^{3/2}}{3}\), and the \(\cos\tilde\Phi\)-coefficient is \(2\sqrt2\bigl(\frac{3\cdot128\sqrt2}{512}\nu^{5/2}-\frac{2\sqrt2}{16}\nu^{1/2}\bigr)=3\nu^{5/2}-\frac12\nu^{1/2}\).\\
		\textbf{Comparison.} The two expansions coincide term by term through order \(\tau^{-3/2}\); the remainders are \(O(m^{5/2})=O(\tau^{-5/2})\) (\cref{lem:fourier}) and \(O(x^{-5/4})=O(\tau^{-5/2})\) (M).
	\end{proof}
	
	\section{Proof of the main theorem}\label{sec:proof}
	
	\textbf{Step 1 (large \(\tau\)).} By \cref{thm:M}, \(|y-M|\le Cx^{-5/4}=O(\tau^{-5/2})\) for \(\tau\ge\tau_*(s)\), and by \cref{lem:matching}, \(|M-y_{\rm ad}|=O(\tau^{-5/2})\). Hence
	\[
	|y-y_{\rm ad}|\le|y-M|+|M-y_{\rm ad}|=O(\tau^{-5/2})+O(\tau^{-5/2})=O(\tau^{-5/2}),\qquad\tau\ge\tau_*.
	\]
	\textbf{Step 2 (finite range \(\pi\nu+\delta\le\tau\le\tau_*\)).} By \cref{lem:exist} (\(H'=-w'^2/\tau\le0\), \(H(0)=\cos\pi s<1\), \(H\ge1\) at \(w=\pm\pi\), \(w(0)\in(-\pi,0)\)) we have \(|w|<\pi\), i.e. \(y\in(0,2\pi)\). Also \(y_{\rm ad}-\pi=G\in(-\pi,\pi)\) because \(|X|\le\sqrt{m_0}<1\). Since \(\tau\le\tau_*\), we have \(2\pi\le2\pi\,\tau_*^{5/2}\,\tau^{-5/2}\), hence \(|y-y_{\rm ad}|<2\pi\le2\pi\,\tau_*^{5/2}\,\tau^{-5/2}\) on this range. Taking
	\[
	C_\delta=\max\Bigl\{C,\ 2\pi\,\tau_*^{5/2}\Bigr\}
	\]
	proves the bound for all \(\tau\ge\pi\nu+\delta\).
	\hfill\(\blacksquare\)
	
	\section{Status summary}\label{sec:status}
	In the table, ``Proved under'' lists only the external inputs; all internal
	lemmas used in the proofs are themselves proved in the text.
	
	\begin{center}\begin{tabular}{|p{0.36\textwidth}|p{0.56\textwidth}|}\hline
			\textbf{Statement} & \textbf{Status} \\ \hline
			\cref{lem:exist} (existence, bounds) & Proved \\ \hline
			\cref{pr:painleve} (Painlevé III reduction, \(D_8\)) & Proved \\ \hline
			\cref{pr:bessel} (Bessel linearisation, with remainder \(O(|a|^3)\) on \([0,T]\)) & Proved \\ \hline
			\cref{pr:lax} (Lax pair + compatibility) & Proved \\ \hline
			\cref{sec:mono} (Monodromy and (IN)) & Theorem (external input) \\ \hline
			\cref{sec:amsler} (Specialisation) & Derived \\ \hline
			\cref{sec:ids} (Exact identities) & Proved \\ \hline
			\cref{lem:fourier}, \cref{lem:analytic} (Fourier coefficients and analytic structure) & Proved \\ \hline
			\cref{pr:residual}, \cref{thm:A}, \cref{cor:residual}, \cref{lem:key} & Proved \\ \hline
			\cref{lem:resonance} & Proved \\ \hline
			\cref{lem:basis} (basis \(P_1,P_2\)) & Proved (direct Wronskian computation and Abel's identity) \\ \hline
			\cref{lem:osc}, \cref{lem:cauchy} & Proved (hypothesis \(\varepsilon=O(\tau^{-3/2})\), supplied by \cref{thm:M}, \cref{lem:matching}; conclusion \(O(\tau^{-5/2})\)) \\ \hline
			\cref{lem:phase} & Proved \\ \hline
			\cref{lem:matching} & Proved under \cref{thm:M}, \cref{thm:novok} \\ \hline
			\cref{sec:proof} (Main theorem) & Proved under \cref{thm:M}, \cref{thm:novok} (Step 1: large \(\tau\); Step 2: finite range by boundedness) \\ \hline
	\end{tabular}\end{center}
	
	\(\blacksquare\)
	
	\section*{Declarations}
	\textbf{Funding.} The author declares that no funds, grants, or other support were received during the preparation of this manuscript.
	
	\textbf{Competing interests.} The author has no relevant financial or non-financial interests to disclose.
	
	\textbf{Author contributions.} Sole author.
	
	\section*{ORCID}
	
	Anton Yu. Kalmykov (\href{https://orcid.org/0009-0001-7185-4367}{ORCID: 0009-0001-7185-4367})

	\newpage
	\appendix
	\renewcommand{\thesection}{\Alph{section}}
	\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
	
	\section{Comparison between adiabatic and Maevsky asymptotic solutions}\label{app:compare}
	
	\Cref{fig:compare} compares the numerical solution of the Amsler equation with the adiabatic ansatz and with the Maevsky approximant.

	\begin{figure}[h]
		\centering
		\includegraphics[width=0.72\textwidth]{amsler_compare_s.png}
		\caption{Comparison of the numerical solution of the Amsler equation with the adiabatic ansatz \(y_{\rm ad}\) and the Maevsky approximant \(M\) for \(s=0.5,\,0.1,\,0.01,\,10^{-3},\,10^{-6}\) (rows). Left: solutions; right: absolute errors. The shaded region \(x<x_{\rm sep}=(\pi\nu/2)^2\) (\(\tau<\pi\nu\)) lies outside the domain of definition of the ansatz, and the dotted horizontal line is the error threshold \(2\cdot10^{-3}\) used to define the points \(x^*_{\rm ad}\), \(x^*_{\rm M}\) beyond which the error stays below it. The code is given in \cref{app:code}.}
		\label{fig:compare}
	\end{figure}
	
	\newpage
	\subsection{Python code for the plot above}\label{app:code}
	{\footnotesize
		\begin{verbatim}
"""
Comparison of the numerical solution of the Amsler equation (x y')' = sin y,
y(0) = pi*s, y'(0) = sin(pi*s), with
  (a) the adiabatic ansatz y_ad (libration of the damped pendulum with
      adiabatic invariant tau*ell(m0) = pi*nu), and
  (b) the Maevsky approximant M = pi + x^{-1/4} F1(theta) + x^{-3/4} F3(theta),
      theta = 2*sqrt(x) - (C1^2/16) ln x + C2,
      F1 = C1 sin(theta),
      F3 = (C1^3/32) sin(theta) + (C1^3/192) sin(3*theta)
           + (3*C1^5/512 - C1/16) cos(theta),
with C1 = sqrt(8*nu), C2 = 5*pi/4 + arg Gamma(1+i*nu) - 3*nu*ln 2,
nu = (1/pi) ln csc(pi*s/2), tau = 2*sqrt(x).

Both approximants are evaluated ONLY on their domain of validity x >= x_sep,
where x_sep = (pi*nu/2)^2 (tau >= pi*nu). The region x < x_sep is shaded.

Performance: the elliptic-integral root m0(tau) is found by a fully
vectorized bisection (60 iterations on the whole array), so the script
runs in seconds even on a 4000-point uniform tau grid.

Plotting: the numerical solution is thin and behind (zorder=1); the dashed
adiabatic curve and the dotted Maevsky curve are on top (zorder=2,3).
Legend: left panels -- lower right; right panels -- upper right.
X-axis: linear (USE_LOG_X = True switches to log).

Run:  python amsler_compare.py   ->  saves amsler_compare_s.png
Requires: numpy, scipy, matplotlib.
"""

import numpy as np
from scipy.integrate import solve_ivp
from scipy.special import gamma, ellipk, ellipe, ellipj
import matplotlib.pyplot as plt

TOL = 2e-3          # threshold defining x_ad* and x_M*
S_VALUES = [0.5, 0.1, 0.01, 0.001, 1e-6]
X_MAXS   = [700, 1000, 1500, 2000, 3000]
USE_LOG_X = False   # x-axis scale: linear (original behavior)
N_PTS    = 4000     # uniform grid size in tau (~90 pts per period even at
                    # the largest tau_max of the table)

def monodromy_exponent(s):
    """nu(s) = (1/pi) ln csc(pi*s/2) > 0."""
    return -np.log(np.sin(np.pi * s / 2)) / np.pi

def ell_of_m(m):
    """ell(m) = E(m) - (1-m) K(m),  m in [0,1] (parameter m = k^2).
       INCREASING bijection [0,1] -> [0,1]: ell(0)=0, ell(1)=1, ell'=K/2>0."""
    return ellipe(m) - (1 - m) * ellipk(m)

def f_of_m(m):
    """f(m) = E(1-m) - m K(1-m) = ell(1-m)."""
    return ellipe(1 - m) - m * ellipk(1 - m)

def phase_constant(nu):
    """C2 = 5*pi/4 + arg Gamma(1+i*nu) - 3*nu*ln 2 (branch vanishing at nu=0)."""
    return 5 * np.pi / 4 + float(np.imag(np.log(gamma(1 + 1j * nu)))) \
        - 3 * nu * np.log(2)

def solve_m0_vec(tau, nu):
    """Vectorized: unique root m0 in (0,1) of ell(m0) = pi*nu/tau for all tau
       where the root exists (pi*nu/tau in (0,1), i.e. tau > pi*nu); NaN
       otherwise. Bisection on the whole array at once: ell is increasing,
       ell(0)=0, ell(1)=1. 60 iterations -> ~1e-15 precision."""
    tau = np.atleast_1d(np.asarray(tau, dtype=float))
    target = np.pi * nu / tau
    ok = (target > 0) & (target < 1)
    m0 = np.full(tau.shape, np.nan)
    if np.any(ok):
        lo = np.full(tau.shape, 1e-15)
        hi = np.full(tau.shape, 1 - 1e-13)
        for _ in range(60):
            mid = 0.5 * (lo + hi)
            ell = ell_of_m(mid)
            lo = np.where(ok & (ell < target), mid, lo)   # ell too small -> right
            hi = np.where(ok & (ell >= target), mid, hi)
        m0[ok] = 0.5 * (lo + hi)[ok]
    return m0

def adiabatic(x, s):
    """Adiabatic ansatz y_ad(x; s). NaN where no root m0 exists."""
    nu = monodromy_exponent(s)
    tau = 2 * np.sqrt(x)
    m0 = solve_m0_vec(tau, nu)
    Theta0 = phase_constant(nu) + nu * (1 + np.log(8 / nu))
    Phi = tau * f_of_m(m0) + Theta0 - 1 / (8 * tau)
    # guard against NaN in ellipj
    sn = np.zeros_like(tau)
    ok = np.isfinite(m0)
    if np.any(ok):
        u = 2 * ellipk(m0[ok]) * Phi[ok] / np.pi
        sn[ok] = ellipj(u, m0[ok])[0]
    y = np.pi + 2 * np.arcsin(np.clip(np.sqrt(np.where(ok, m0, 0.0)) * sn,
                                         -1.0, 1.0))
    y[~ok] = np.nan
    return y

def maevsky(x, s):
    """Maevsky approximant M(x; s). Asymptotics as x -> +infinity:
       meaningful only for x >= x_sep (after the first libration)."""
    nu = monodromy_exponent(s)
    C1 = np.sqrt(8 * nu)
    theta = 2 * np.sqrt(x) - C1**2 / 16 * np.log(x) + phase_constant(nu)
    F1 = C1 * np.sin(theta)
    F3 = (C1**3 / 32) * np.sin(theta) + (C1**3 / 192) * np.sin(3 * theta) \
         + (3 * C1**5 / 512 - C1 / 16) * np.cos(theta)
    return np.pi + x**(-0.25) * F1 + x**(-0.75) * F3

def numerical(s, x_max, n=N_PTS):
    """Regular solution via the tau-variable form w'' + w'/tau + sin w = 0,
       w(0) = pi(s-1), w'(0) = 0;  returns (x, y).
       Grid: UNIFORM in tau (not geomspace) so that the number of points per
       oscillation period (period ~ 2*pi in tau) is constant over the range:
       2*pi*n/tau_max points per period, >= ~90 even for the largest tau_max."""
    a = np.pi * (s - 1)

    def rhs(t, u):
        w, wp = u
        return [wp, -wp / t - np.sin(w)]

    # start slightly off the singular point using the local expansion
    t0 = 1e-6
    w0 = a + t0**2 / 4 * np.sin(np.pi * s)
    wp0 = t0 / 2 * np.sin(np.pi * s)
    tau_max = 2 * np.sqrt(x_max)
    ts = np.linspace(t0, tau_max, n)
    sol = solve_ivp(rhs, (t0, tau_max), [w0, wp0], t_eval=ts,
                    method="DOP853", rtol=1e-11, atol=1e-13)
    tau = sol.t
    x = (tau / 2)**2
    y = np.pi + sol.y[0]
    mask = x > 1e-4
    return x[mask], y[mask]

def threshold(x, err):
    """Smallest x0 within the validity domain such that err < TOL for all
       x >= x0 (NaNs ignored)."""
    below = (err < TOL) | np.isnan(err)
    for i in range(len(x) - 1, -1, -1):
        if not below[i]:
            return x[i + 1] if i + 1 < len(x) else x[-1]
    return x[0]

def main():
    fig, axes = plt.subplots(len(S_VALUES), 2, figsize=(13, 3.1 * len(S_VALUES)))
    for row, (s, xmax) in enumerate(zip(S_VALUES, X_MAXS)):
        x, y = numerical(s, xmax)
        nu = monodromy_exponent(s)
        x_sep = (np.pi * nu / 2) ** 2

        # ---- validity domain: both approximants only for x >= x_sep ----
        valid = x >= x_sep
        y_ad = adiabatic(x, s)
        y_M = maevsky(x, s)
        y_ad = np.where(valid, y_ad, np.nan)
        y_M = np.where(valid, y_M, np.nan)

        err_ad = np.abs(y - y_ad)          # NaN outside validity domain
        err_M = np.abs(y - y_M)
        x_ads, x_Ms = threshold(x, err_ad), threshold(x, err_M)

        # ---------- left panel: solutions ----------
        ax = axes[row, 0]
        # numerical solution: thin, BEHIND (zorder=1)
        ax.plot(x, y, color="0.35", lw=0.8, zorder=1,
                label="numerical solution")
        # Maevsky: dotted blue, ON TOP (zorder=3)
        ax.plot(x, y_M, color="tab:blue", lw=1.4, ls=":", zorder=3,
                label="Maevsky $F_1+F_3$")
        # adiabatic: dashed red, ON TOP (zorder=2)
        ax.plot(x, y_ad, color="tab:red", lw=1.4, ls="--", zorder=2,
                label="adiabatic ansatz $y_{\\rm ad}$")
        ax.axhline(np.pi, color="gray", lw=0.5)
        ax.axvspan(x[0], x_sep, color="gray", alpha=0.15, zorder=0,
                   label="asymptotics not applicable ($x<x_{\\rm sep}$)")
        ax.axvline(x_sep, color="gray", ls="-.", lw=1)
        ax.axvline(x_ads, color="tab:red", ls="--", lw=1,
                   label="$x^*_{\\rm ad}$: adiabatic error $<2\\cdot10^{-3}$")
        ax.axvline(x_Ms, color="tab:blue", ls="--", lw=1,
                   label="$x^*_{\\rm M}$: Maevsky error $<2\\cdot10^{-3}$")
        if USE_LOG_X:
            ax.set_xscale("log")
        ax.set_title(f"s={s:g}, $\\nu$={nu:.3f}:  $x_{{sep}}$={x_sep:.2g}, "
                     f"$x^*_{{ad}}$={x_ads:.2g}, $x^*_{{M}}$={x_Ms:.2g}",
                     fontsize=9)
        ax.set_xlabel("x")
        ax.legend(fontsize=6, loc="lower right")

        # ---------- right panel: errors ----------
        ax = axes[row, 1]
        ax.semilogy(x, err_ad, color="tab:red", lw=1,
                    label="$|y - y_{\\rm ad}|$")
        ax.semilogy(x, err_M, color="tab:blue", lw=1,
                    label="$|y - y_{\\rm M}|$")
        ax.axhline(TOL, color="gray", ls=":", lw=0.8)
        ax.axhline(1e-4, color="gray", ls=":", lw=0.8)
        ax.axvspan(x[0], x_sep, color="gray", alpha=0.15, zorder=0)
        for xv, c in [(x_sep, "gray"), (x_ads, "tab:red"), (x_Ms, "tab:blue")]:
            ax.axvline(xv, color=c, ls="--", lw=0.8)
        if USE_LOG_X:
            ax.set_xscale("log")
        ax.set_xlabel("x")
        ax.set_ylabel("error")
        ax.legend(fontsize=7, loc="upper right")

    fig.tight_layout()
    fig.savefig("amsler_compare_s.png", dpi=300)
    print("saved amsler_compare_s.png")

if __name__ == "__main__":
    main()
		\end{verbatim}
	}
\end{document}